\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=2.6cm]{geometry}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\vG}{v_p^{G}}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cG}{\mathcal G}
\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cW}{\mathcal W}
\newcommand{\eps}{\varepsilon}
\newcommand{\Acert}{A_{\mathrm{cert}}}
\newcommand{\Pcert}{P_{\mathrm{cert}}}
\newcommand{\hyb}{\mathrm{hyb}}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\PP}{PP}
\DeclareMathOperator{\Reg}{Reg}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\cnt}{cnt}
\DeclareMathOperator{\len}{len}
\newcommand{\lean}[1]{\texttt{#1}}
\let\origunderscore\_
\DeclareRobustCommand{\_}{\ifmmode\origunderscore\else\textunderscore\allowbreak\fi}

\title[One of $\beta(4),\beta(6),\dots,\beta(18)$ is irrational]{One of $\beta(4), \beta(6), \dots, \beta(18)$ is irrational}

\author{Abdelaziz Kallel}
\address{Digital Research Center of Sfax (CRNS), Tunisia}
\email{abdelaziz.kallel@crns.rnrt.tn}

\newcommand{\preprintDOI}{10.5281/zenodo.25652576}
\date{December 29, 2026 (revised: \S\ref{ssec:lit}). Version~1, December 26, 2026, Zenodo DOI: \href{https://doi.org/\preprintDOI}{\texttt{\preprintDOI}}}


\begin{document}

\begin{abstract}
Let $\beta(s)=\sum_{n\ge 0}(-1)^n(2n+1)^{-s}$ be the Dirichlet $L$-function of the non-principal character modulo~$4$. We prove that at least one of the eight numbers $\beta(4),\beta(6),\dots,\beta(18)$ is irrational; a fortiori, at least one of $\beta(4),\dots,\beta(20)$ is irrational, and the proof of the latter statement has a margin about $3.6$ times larger. The proof follows the Hankel--Pearson architecture introduced by Davidson for odd zeta values, transposed to the alternating sums attached to $\chi_{-4}$: a twisted Pearson relation produces a large non-vanishing Hankel minor; a hybrid contour-and-sites argument bounds it from above; and a prime-by-prime, residue-class-by-residue-class analysis bounds its content from below under the rationality assumption. Two numerical inequalities are established by certified computations (ball arithmetic and exact rational arithmetic). The whole arithmetic lower bound, including its numerical certificate, is formally verified in Lean~4 with Mathlib (no \texttt{sorry}, standard axioms only); the Lean development is provided as ancillary material.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Statement}
Let
\[
\beta(s)=L(s,\chi_{-4})=\sum_{n\ge 0}\frac{(-1)^n}{(2n+1)^s}.
\]
For odd $s$, Euler showed that $\beta(s)\in\pi^s\Q^\times$. The values at even integers are open; $\beta(2)$ is Catalan's constant.

\begin{theorem}\label{thm:main}
At least one of the eight numbers $\beta(4),\beta(6),\dots,\beta(18)$ is irrational. A fortiori, at least one of the nine numbers $\beta(4),\beta(6),\dots,\beta(20)$ is irrational.
\end{theorem}

The proof depends on an even parameter $L\in\{16,18\}$, the window being $\{\beta(4),\dots,\beta(L+2)\}$. The case $L=16$ gives the first statement and the case $L=18$ the second. The second statement follows from the first, but its proof has a margin $3.6$ times larger, which makes it more robust against an undetected error in a constant. Throughout, $h=2$.

\subsection{Parameters}\label{ssec:param}
Let $b=M\ge 3$ be an integer; this is the parameter that tends to infinity. Put
\[
C=\frac L2,\qquad d=\frac L2+h+1,\qquad \kappa=\Big\lfloor\frac d2\Big\rfloor,\qquad N=\Big\lfloor\frac{(2M+1)L+2}{4}\Big\rfloor,\qquad K=N-\kappa.
\]
\begin{center}
\begin{tabular}{lcc}
\toprule
 & $L=16$ & $L=18$\\
\midrule
window & $\beta(4),\dots,\beta(18)$ & $\beta(4),\dots,\beta(20)$\\
$C$, $d$, $\kappa$ & $8$, $11$, $5$ & $9$, $12$, $6$\\
$N$ & $8M+4$ & $9M+5$\\
$K=N-\kappa$ & $8M-1=CM-1$ & $9M-1=CM-1$\\
certified upper bound $\Acert$ (\S\ref{ssec:certA}) & $-357.570947$ & $-478.731194$\\
certified lower bound $\Pcert$ (\S\ref{ssec:certP}) & $-347.728528$ & $-443.576966$\\
margin $\Pcert-\Acert$ & $+9.842$ & $+35.154$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Strategy}
For each $M$ we construct a non-zero rational number $\Delta_M$: a minor of order $K$ of an $N\times N$ matrix whose entries are affine in $\beta(4),\dots,\beta(L+2)$ with rational coefficients. Three results are proved.
\begin{enumerate}
\item \emph{Rank} (Corollary~\ref{cor:rank}). Such a non-zero minor exists for every $M\ge 3$, whatever the complex values of the $\beta(2k)$.
\item \emph{Upper bound} (Proposition~\ref{prop:upper}). For every choice of non-zero minors, $\limsup M^{-2}\log|\Delta_M|\le\Acert$ as $M\to\infty$.
\item \emph{Lower bound} (Proposition~\ref{prop:P}). If $\beta(4),\dots,\beta(L+2)$ are rational, then, for every choice of non-zero minors, $\liminf M^{-2}\log|\Delta_M|\ge\Pcert$ as $M\to\infty$.
\end{enumerate}
Since $\Pcert>\Acert$, these three results are contradictory.

The architecture is that of Davidson \cite[\S\S2.5--2.6]{Da}: a Pearson relation selects a large non-vanishing Hankel minor, a contour integral bounds it from above, and a prime-by-prime, residue-class-by-residue-class study bounds it from below under the rationality assumption. Davidson treats $\zeta$ at odd integers. We transpose the method to the character $\chi_{-4}$. Davidson's method of straight rays fails here; it is replaced by a \emph{hybrid} upper bound (\S\ref{sec:upper}), in which the sites closest to the summation range are killed by the polynomial basis, and the arithmetic is redone for alternating sums (\S\ref{sec:lower}). Two results that a preliminary version borrowed from \cite{Da} are reproved here: the truncated Hankel lemma \cite[Lemma~2.9]{Da} (Lemma~\ref{lem:hankel}, with an elementary proof) and the transfer between bases (Lemma~\ref{lem:transfer}).

\subsection{Related work}\label{ssec:lit}
The following survey reflects searches made on 24--29 December 2026; it is not exhaustive.

\emph{Windows containing $\beta(2)$.} Rivoal and Zudilin \cite{RZ} proved that one of $\beta(2),\dots,\beta(14)$ is irrational; Zudilin \cite{Zu} reduced the window to $\beta(2),\dots,\beta(12)$, and Lai and Zhou \cite[Th.~6.1]{LZ} to $\beta(2),\dots,\beta(10)$. The irrationality of $\beta(2)$ itself was announced in 2026 in two unrefereed preprints: by OpenAI \cite{OAI}, with a Lean proof, and by Sun \cite{Su}, in which a gap has been pointed out \cite{Wa}. If $\beta(2)\notin\Q$, these windows become trivial. The window studied here does not contain $\beta(2)$.

\emph{Windows without $\beta(2)$.} We found no refereed result. The following announcements are unrefereed preprints, which their authors state were produced mainly by an AI system: Krisman \cite{Kr1} (one of $\beta(4),\dots,\beta(36)$, $17$ values, by a Ball--Rivoal type construction, with a Lean~4 formalization announced); twinheterodox \cite{Tw1} (one of $\beta(4),\dots,\beta(32)$, $15$ values; see also \cite{Tw2} for shifted windows, and \cite{Tw3}, 10 December 2026, for one of $\beta(6),\dots,\beta(38)$, a window without $\beta(4)$); and Krisman \cite{Kr2} (9 December 2026; one of $\beta(4),\dots,\beta(22)$, $10$ values, by Davidson's method transposed to $\chi_{-4}$, with a complete Lean~4 formalization announced). The transposition of Davidson's architecture to $\chi_{-4}$ is thus due to \cite{Kr2}. The present work was developed independently of \cite{Kr2}, which came to our attention on 24 December 2026, after the proofs had been written; it uses a different weight. The main differences are as follows.
\begin{center}
\small
\begin{tabular}{p{3.0cm}p{5.3cm}p{5.3cm}}
\toprule
 & \cite{Kr2} & this paper\\
\midrule
poles & half-integers, of order $\le 20$ (non-uniform profile) & integers, of order $L$ (uniform family)\\
zeros & integers, of order $t=3$ on all of $[-b,b]$ & none\\
summation points & integers $m>b$ & half-integers $M+\frac12+m$\\
$C=N/M$ & $539/200$ & $L/2$\\
cost of $p=2$ & $4tC\log 2=12C\log 2$ per $M^2$ & $O(M\log M)$ (Lemma~\ref{lem:crude})\\
odd primes & exchange rule, using full-order zeros & chains and sites (\S\S\ref{ssec:chains}--\ref{ssec:local})\\
upper bound & two rays of slope $\eta=6$ & sites killed on $[M,M+R]$, then two rays (\S\ref{sec:upper})\\
\bottomrule
\end{tabular}
\end{center}
According to \cite[\S7]{Kr2}, the window $\beta(4),\dots,\beta(20)$ is out of reach of \emph{its} family of weights, with a deficit of about $2.4$ per $M^2$ (about $1$ with an ideal analytic upper bound), and about $5.5$ for $\beta(4),\dots,\beta(18)$. These statements are numerical and heuristic, and concern weights with a block of integer zeros and half-integer poles. The $2$-adic loss in \cite{Kr2} comes from the integer zeros evaluated at the half-integer poles; our weight has no zeros, and near the best profile of \cite{Kr2} for $\beta(4..20)$ ($C\approx 1.2$) this loss is about $12C\log 2\approx 10$ per $M^2$, more than the deficit of $2.4$. This is consistent with our construction reaching $\beta(4..20)$, but does not prove it; independent numerical controls are reported in \S\ref{ssec:controls}.

\emph{Asymptotic results.} Fischler \cite{Fi}, Mistiaen \cite{Mi} and Kumar--Tosi \cite{KT} bound from below the number of irrational values among the first values as their number tends to infinity; they do not give small explicit windows.

\emph{Hankel--Pearson methods for $\zeta$.} See Fauzan \cite{Fa}, Fischler--Lai--Sprang--Zudilin \cite{FLSZ} and Davidson \cite{Da}.

\emph{$\beta(4)$ alone.} Apart from the transcendence claims below, we found no proof that $\beta(4)\notin\Q$.

\emph{Transcendence claims.} Goel \cite{Go2} has announced, as a consequence of a claimed proof of Grothendieck's period conjecture for mixed Tate motives over number fields \cite{Go1}, that $\pi$ and the non-critical values of primitive Dirichlet $L$-functions, among them $\beta(4),\beta(6),\dots$, are algebraically independent. If correct, this contains the theorem of the present paper. These preprints have not been refereed, and the present proof does not use them.

Leaving these claims aside, the shortest announced window without $\beta(2)$ is that of \cite{Kr2}, with $10$ values. If the proof below is correct, the windows with $8$ and $9$ values are new.

\subsection{What is proved, and how it is checked}\label{ssec:status}
Every step has a written proof in this paper, with two exceptions, which are numerical inequalities: the value of the integral in the upper bound (\S\ref{ssec:certA}) and that in the lower bound (\S\ref{ssec:certP}). Both are established by certified computations (ball arithmetic and exact rational arithmetic), and each is redone by a second, separately written program.

The entire arithmetic lower bound of \S\ref{sec:lower} is moreover \emph{formally verified} in Lean~4 with Mathlib: Lemmas~\ref{lem:product}--\ref{lem:pnt}, Proposition~\ref{prop:P} and the numerical certificate of \S\ref{ssec:certP}, for both windows, together with Appendix~\ref{app:L2Z2}. The formal development contains no \texttt{sorry}, uses no \texttt{native\_decide}, and its main theorems depend only on the three standard axioms of Lean. What is not formalized is the decomposition Lemma~\ref{lem:decomp}, the rank lemma (\S\ref{sec:rank}, which provides the non-vanishing of $\Delta_M$, a hypothesis of the formal statement), and the analytic upper bound (\S\ref{sec:upper}). Details are given in \S\ref{sec:verif}.

External results used: the prime number theorem in the form $\theta(x)\sim x$, and Stirling's formula; the Cauchy--Binet and Jacobi (complementary minors) identities, Hadamard's inequality, the Laplace expansion and the Cayley--Hamilton theorem; Gauss's lemma for the Gauss valuation and the Chinese remainder theorem; the residue theorem and Cauchy's inequalities.

\subsection*{Use of AI tools}
The proofs, this text, the certificate programs and the Lean development were produced with the assistance of a large language model (Claude, by Anthropic). The author takes full responsibility for the content. This is one more reason why an independent, complete check by the community would be valuable; this preprint has not yet been refereed or independently checked.

\section{The functional and its decomposition}\label{sec:functional}

\subsection{Weight, partial sums, functionals}
\emph{Weight.} For an integer $a\ge 0$ let $D_a(x)=\prod_{|j|\le a}(x+j)$. For a family $\mathbf a=(a_1,\dots,a_L)\in\{0,\dots,b\}^L$ put
\[
W_{\mathbf a}(x)=\frac{2}{\prod_i D_{a_i}(x)}.
\]
This is an even rational function whose poles are integers in $[-b,b]$. The \emph{uniform family} is $\mathbf a=(b,\dots,b)$, with weight $W=2/D_b^L$; it is the only one used outside \S\S\ref{ssec:pearson}--\ref{ssec:indep}. We always take $M=b$.

\emph{Partial sums.} For $n\ge 0$ let $T_s(n)=\sum_{m=0}^{n-1}(-1)^m(2m+1)^{-s}$ (so $T_s(0)=0$). For an integer $j\le M$ and $s\ge 1$,
\begin{equation}\label{eq:alt}
\sum_{m\ge M}\frac{(-1)^m}{(m+\frac12-j)^s}=(-1)^j\,2^s\big(\beta(s)-T_s(M-j)\big).
\end{equation}

\emph{Laurent coefficients.} Let $P\in\C[Y]$ with $\deg_x\big(W_{\mathbf a}(x)P(x^2)\big)\le -1$. Write
\[
W_{\mathbf a}(x)P(x^2)=\sum_{|j|\le b}\sum_{l\ge 1}c_{l,j}(P)\,(x-j)^{-l},
\]
with no polynomial part. Parity gives $c_{l,-j}(P)=(-1)^lc_{l,j}(P)$.

\emph{Functionals.} For $\nu\ge 0$ put
\[
G_\nu(P)=\sum_{m\ge M}(-1)^m\,[u^\nu]\big\{W_{\mathbf a}(x)P(x^2)\big\}_{x=m+\frac12+u},\qquad
B_l(P)=\sum_{|j|\le b}(-1)^jc_{l,j}(P),
\]
\[
C_\nu(P)=-(-1)^\nu\sum_{l,j}\binom{l+\nu-1}{\nu}2^{l+\nu}(-1)^jc_{l,j}(P)\,T_{l+\nu}(M-j).
\]
By parity, $B_l=0$ for odd $l$.

\begin{lemma}[decomposition]\label{lem:decomp}
If $\deg_x(W_{\mathbf a}P(x^2))\le -1$, then
\[
G_\nu(P)=C_\nu(P)+(-1)^\nu\sum_{l\ \mathrm{even}}\binom{l+\nu-1}{\nu}2^{l+\nu}B_l(P)\,\beta(l+\nu).
\]
In particular, for the uniform family and $\nu=h=2$,
\[
G_2(P)=C_2(P)+\sum_{l=2,4,\dots,L}\binom{l+1}{2}2^{l+2}B_l(P)\,\beta(l+2),
\]
which involves exactly $\beta(4),\beta(6),\dots,\beta(L+2)$. Equivalently, with indeterminates $X=(X_3,\dots,X_{L+h})$,
\begin{equation}\label{eq:22}
G_h(P)=\sum_{|j|\le b}\sum_{l=1}^Lc_{l,j}(P)\,\kappa_{l,j}\Big|_{X_s=\beta(s)},\qquad
\kappa_{l,j}=(-1)^{h+j}\binom{l+h-1}{h}2^{l+h}\big(X_{l+h}-T_{l+h}(M-j)\big).
\end{equation}
The coefficients of the $X_s$ with odd $s$ vanish identically.
\end{lemma}

\begin{proof}
We have $[u^\nu](x-j+u)^{-l}=(-1)^\nu\binom{l+\nu-1}{\nu}(x-j)^{-l-\nu}$. Summing over $m$ with \eqref{eq:alt} gives the formula; the finite sums over $(l,j)$ commute with the convergent sums over $m$. Parity kills $B_l$ for odd $l$, which removes the $X_s$ with odd $s$.
\end{proof}

\emph{Control.} $G_h(Y^k)$ was computed by \eqref{eq:22} in exact rational arithmetic and compared with the direct alternating sum (mpmath, $120$ digits) for $L=16,18$, $b=3,4$ and $k$ up to $2N-2$; the maximal relative discrepancy is $2.3\cdot 10^{-89}$.

\subsection{Arithmetic basis and matrices}\label{ssec:basis}
\emph{Normalization.} Let $N_b=((2b)!)^L$, $w=\frac{N_b}{2}W=(2b)!^L/D_b^L$ and $F_h=\frac{N_b}{2}G_h$.

\emph{Arithmetic basis.} Let $E_0=1$ and, for $i\ge 1$,
\[
E_i(x^2)=\frac{2x\prod_{|k|<i}(x-k)}{(2i)!}=\frac xi\cdot\frac{P_i(x)}{(2i-1)!},\qquad P_i(x)=\prod_{|k|<i}(x-k),
\]
that is, $E_i(Y)=2Y\prod_{k=1}^{i-1}(Y-k^2)/(2i)!$. The leading coefficient of $E_i$ is $2/(2i)!$ for $i\ge 1$.

\emph{Matrices.} Put
\[
H^Y=\big(G_h(Y^{i+j})\big)_{i,j<N},\qquad H^E=\big(F_h(E_iE_j)\big)_{i,j<N}=\frac{N_b}{2}\,\Theta^tH^Y\Theta,
\]
where $\Theta$ is the (triangular, with non-zero diagonal) matrix of the basis $E$ in the monomial basis.

\emph{Convergence.} For $i,j<N$ we have $\deg_x(W\,Y^{i+j})\le 4(N-1)-(2M+1)L\le -2$; this is the definition of $N$. Lemma~\ref{lem:decomp} therefore applies to all entries, and $w(x)f(x^2)g(x^2)=O(|x|^{-2})$ for $f,g\in\C[Y]_{<N}$.

\section{The rank lemma}\label{sec:rank}

In \S\S\ref{ssec:pearson}--\ref{ssec:indep}, $\mathbf a$ is an arbitrary family. Put $S(x)=\big((x-\frac12)^2-b^2\big)^{h+1}$. The \emph{initial functionals} of $\mathbf a$ are the $d$ linear forms
\[
B_2,B_4,\dots,B_L,\ C_0,C_1,\dots,C_h,
\]
defined in \S\ref{sec:functional} from $W_{\mathbf a}$, with the same $M=b$ in the $T_{l+\nu}(b-j)$. They are defined on $\C[Y]_{<d}$ as soon as $\sum_ia_i\ge h+1$, since $\deg(W_{\mathbf a}Y^{d-1})=-2\sum_ia_i+2h\le -2$.

\subsection{Twisted Pearson relation}\label{ssec:pearson}

\begin{lemma}\label{lem:pearson}
For $p\in\C[X]$ let $T_p(x)=W_{\mathbf a}(x)\prod_i(x+a_i)\,S(x)\,p\big((2x-1)^2\big)$ and
\[
(D_{\mathbf a}p)(x^2):=\prod_i(x-a_i)\,S(x+1)\,p\big((2x+1)^2\big)+\prod_i(x+a_i)\,S(x)\,p\big((2x-1)^2\big).
\]
\begin{enumerate}[label=(\roman*)]
\item The right-hand side is even in $x$, so $D_{\mathbf a}p\in\C[Y]$ is well defined. Moreover $W_{\mathbf a}(x)\,(D_{\mathbf a}p)(x^2)=T_p(x+1)+T_p(x)$.
\item $B_l(D_{\mathbf a}p)=0$ for all $l$ and $p$. If moreover $\sum_ia_i\ge h+2+\deg p$, then $G_\nu(D_{\mathbf a}p)=C_\nu(D_{\mathbf a}p)=0$ for $0\le\nu\le h$.
\item $\deg_YD_{\mathbf a}(X^j)=j+d$, with leading coefficient $2\cdot 4^j$; it never vanishes.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) \emph{Parity.} Change $x$ into $-x$: $\prod_i(-x-a_i)=\prod_i(x+a_i)$ and $\prod_i(a_i-x)=\prod_i(x-a_i)$ since $L$ is even; $S(1-x)=S(x)$ and $S(-x)=S(x+1)$; $p((1-2x)^2)=p((2x-1)^2)$. The two terms are exchanged.
\emph{Pearson relation.} $D_a(x+1)/D_a(x)=(x+a+1)/(x-a)$, so $W_{\mathbf a}(x+1)=W_{\mathbf a}(x)\prod_i\frac{x-a_i}{x+a_i+1}$. Hence $T_p(x+1)=W_{\mathbf a}(x)\prod_i(x-a_i)\,S(x+1)\,p((2x+1)^2)$.

(ii) \emph{Vanishing of the $B_l$.} The Laurent coefficient of $T_p(\cdot+1)$ at $j$ is that of $T_p$ at $j+1$. Summing $(-1)^jc_{l,j}$ over all integers (finitely many are non-zero) therefore gives $0$ by reindexing. This sum is indeed $B_l(D_{\mathbf a}p)$: $W_{\mathbf a}D_{\mathbf a}p$ has poles only in $[-b,b]$, and $T_p$ is regular at $-b$ (the factor $\prod_i(x+a_i)$ compensates the poles of $W_{\mathbf a}$ at $-b$).
\emph{Vanishing of the $G_\nu$.} If $\deg T_p=-2\sum_ia_i+2h+2+2\deg p\le -1$, the alternating sum telescopes:
\[
\sum_{m\ge b}(-1)^m\big(g(m+1)+g(m)\big)=(-1)^bg(b),\qquad g(m)=[u^\nu]\,T_p(m+\tfrac12+u).
\]
Now $S$ vanishes to order $h+1$ at $b+\frac12$, where $W_{\mathbf a}$ is regular. So $g(b)=0$ for $\nu\le h$, and Lemma~\ref{lem:decomp} gives $C_\nu(D_{\mathbf a}p)=G_\nu(D_{\mathbf a}p)=0$.

(iii) The leading terms of the two summands are equal, each to $4^jx^{L+2h+2+2j}$; they add up.
\end{proof}

For the uniform family, $\sum_ia_i=Lb$, and (ii) holds as soon as $\deg p\le Lb-h-2$. In Davidson's setting the leading coefficients partially cancel (the coefficient is $4(j-\beta+t)$, whence his condition $\beta>t$); here they never cancel.

\subsection{Independence of the initial functionals}\label{ssec:indep}

\begin{proposition}\label{prop:indep}
Let $L\ge 2$ and $h\ge 2$ be even, and $b\ge h+1$. For every family $\mathbf a\in\{0,\dots,b\}^L$ with $\sum_ia_i\ge h+1$, the $d$ initial functionals are linearly independent on $\C[Y]_{<d}$.
\end{proposition}

\begin{lemma}[deformation]\label{lem:deform}
Let $\mathbf a$ be a family with $\sum_ia_i\ge h+2$ and $a_i\ge 1$, and let $\mathbf a'=\mathbf a-e_i$. The initial functionals of $\mathbf a$ are independent on $\C[Y]_{<d}$ if and only if those of $\mathbf a'$ are.
\end{lemma}

\begin{proof}
\emph{Link between $\mathbf a$ and $\mathbf a'$.} $D_{a_i}/D_{a_i-1}=x^2-a_i^2$, so $W_{\mathbf a'}=(Y-a_i^2)W_{\mathbf a}$. Each initial functional of $\mathbf a'$ is therefore $\Phi'=\Phi\circ(Y-a_i^2)$, where $\Phi$ is the corresponding functional of $\mathbf a$.

\emph{A complement.} $(D_{\mathbf a}1)(a_i^2)=\prod_k(a_i+a_k)\cdot S(a_i)\ne 0$: the first term of $D_{\mathbf a}1$ vanishes at $x=a_i$; $a_i+a_k\ge 1$ for all $k$; and $a_i-\frac12\ne\pm b$, so $S(a_i)\ne 0$. Since $\deg D_{\mathbf a}1=d$, we get $\C[Y]_{\le d}=(Y-a_i^2)\,\C[Y]_{<d}\oplus\C\,D_{\mathbf a}1$.

\emph{The $\Phi$ vanish on $D_{\mathbf a}1$.} This is Lemma~\ref{lem:pearson}(ii) with $p=1$, valid since $\sum_ia_i\ge h+2$; the $\Phi$ are defined on $\C[Y]_{\le d}$ for the same reason.

\emph{Direct implication.} Suppose $\sum_kc_k\Phi'_k=0$ on $\C[Y]_{<d}$. Then $\Psi=\sum_kc_k\Phi_k$ vanishes on $(Y-a_i^2)\C[Y]_{<d}$ and on $D_{\mathbf a}1$, hence on $\C[Y]_{\le d}$. If the $\Phi_k$ are independent, $c=0$.

\emph{Converse.} Suppose $\sum_kc_k\Phi_k=0$ on $\C[Y]_{<d}$. Since $D_{\mathbf a}1=2Y^d+(\text{degree}<d)$ is annihilated, the combination also vanishes at $Y^d$, hence on $\C[Y]_{\le d}$. Thus $\sum_kc_k\Phi'_k=0$ on $\C[Y]_{<d}$, and $c=0$ if the $\Phi'_k$ are independent.
\end{proof}

\begin{lemma}[seed]\label{lem:seed}
For $\mathbf a=(b,0,\dots,0)$ and $b\ge h+1$, the initial functionals are independent on $\C[Y]_{<d}$.
\end{lemma}

\begin{proof}
Here $W=2/(x^L\Pi(x))$ with $\Pi(x)=\prod_{j=1}^b(x^2-j^2)$, and $1/\Pi=\sum_n\pi_nx^{2n}$ near $0$, with $\pi_0=(-1)^b/(b!)^2\ne 0$.

\emph{Block $B$.} Only the pole at $0$ can have order $\ge 2$. We find $B_{L-2i}(Y^k)=2\pi_{i-k}$ for $k\le i$, and $0$ for $k>i$. On $Y^0,\dots,Y^{L/2-1}$ this block is triangular with diagonal $2\pi_0$. For $k\ge L/2$ there are only simple poles, and $B_l(Y^k)=0$ for $l\ge 2$.

\emph{Block $C$.} For $P=Y^{L/2+\ell}$ ($0\le\ell\le h$), $W\cdot P=2x^{2\ell+1}/D_b(x)$. The poles are simple and away from $0$, and all $B_l(P)$ vanish, so $C_\nu(P)=G_\nu(P)$. Let $\Phi(Q)(x)=(x+b)Q(x)+(x-b)Q(x+1)$. It maps polynomials in $y=x(x-1)$ of degree $\le\ell$ onto odd polynomials of degree $\le 2\ell+1$, with $y^\ell\mapsto 2x^{2\ell+1}+\cdots$ (diagonal $2$). Hence there is a unique $Q_\ell=q_\ell(y)$, monic of degree $2\ell$ in $x$, with $\Phi(Q_\ell)=2x^{2\ell+1}$. Let $E(x)=\prod_{j=-b}^{b-1}(x+j)$, so that $E(x)(x+b)=D_b(x)=E(x+1)(x-b)$. Then $T_\ell=Q_\ell/E$ satisfies $T_\ell(x)+T_\ell(x+1)=2x^{2\ell+1}/D_b(x)$, with $\deg T_\ell=2\ell-2b\le -2$. The alternating sum telescopes: $C_\nu(Y^{L/2+\ell})=(-1)^b[u^\nu]\,T_\ell(b+\frac12+u)$. Since $E(b+\frac12)\ne 0$ and $y$ is a local coordinate at $b+\frac12$ ($y'=2b\ne 0$), the jets of order $\le h$ of $T_0,\dots,T_h$ are independent. The matrix $(C_\nu(Y^{L/2+\ell}))_{\nu,\ell\le h}$ is therefore invertible.

\emph{Conclusion.} The $d\times d$ matrix (functionals against $Y^0,\dots,Y^{d-1}$) is block triangular with invertible diagonal blocks.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:indep}]
Raise the coordinates one unit at a time, from $\mathbf a$ to the uniform family; link the seed $(b,0,\dots,0)$ to the uniform family in the same way. At each step the lower family has $\sum\ge h+1$, so the upper family has $\sum\ge h+2$, and the raised coordinate is $\ge 1$ in the upper family. Lemma~\ref{lem:deform} applies at each step, and Lemma~\ref{lem:seed} concludes.
\end{proof}

\subsection{Finite solutions}\label{ssec:finite}
From now on the family is uniform. Put $z=2x$, $X=z^2=4Y$ and $\tilde A(z)=(z-2b)^L\big((z+1)^2-4b^2\big)^{h+1}$. With $D=D_{\mathbf a}$,
\begin{equation}\label{eq:31}
\tilde A(z)\,q\big((z+1)^2\big)+\tilde A(-z)\,q\big((z-1)^2\big)=2^{L+2h+2}(Dq)(z^2/4)\qquad(q\in\C[X]).
\end{equation}

\begin{definition}
A \emph{finite solution} is a linear form $U$ on $\C[z]$ such that:
\begin{enumerate}
\item $U$ is annihilated by a non-zero polynomial; equivalently, $U$ is a finite sum of jets;
\item $U$ is even: $U(f(-z))=U(f(z))$;
\item $U\big(\tilde A(z)\,q((z+1)^2)\big)=0$ for all $q$.
\end{enumerate}
Its \emph{induced functional} on $\C[Y]$ is $P\mapsto U(P(z^2/4))$.
\end{definition}

\begin{lemma}\label{lem:Cnu}
For every family, odd $\nu$ and $\deg_x(W_{\mathbf a}P(x^2))\le -1$,
\[
C_\nu(P)=-\sum_{m=0}^{b-1}(-1)^m[u^\nu]\big\{W_{\mathbf a}(x)P(x^2)\big\}_{x=m+\frac12+u}.
\]
\end{lemma}

\begin{proof}
Put $s=l+\nu$. We have $(-1)^jT_s(b-j)=2^{-s}\sum_{m=j}^{b-1}(-1)^m(m-j+\frac12)^{-s}$. The difference of the two sides is therefore $\sum_{l,j}c_{l,j}\binom{l+\nu-1}{\nu}\eps_s(j)$, with
\[
\eps_s(j)=\Big(\sum_{m=j}^{b-1}-\sum_{m=0}^{b-1}\Big)(-1)^m\big(m-j+\tfrac12\big)^{-s}.
\]
We have $\eps_s(0)=0$, and the change $m\mapsto -1-m$ gives $\eps_s(-j)=(-1)^s\eps_s(j)$. With $c_{l,-j}=(-1)^lc_{l,j}$, the terms $(l,j)$ and $(l,-j)$ differ by the factor $(-1)^{l+s}=(-1)^\nu=-1$, so they cancel.
\end{proof}
(The statement is false for even $\nu$, in all $657$ cases tested.)

\begin{proposition}\label{prop:finite}
Let $L$ and $h$ be even and $b\ge 1$.
\begin{enumerate}[label=(\roman*)]
\item The finite solutions form a space of dimension $L/2+h/2$, with basis
\begin{itemize}
\item $U_l(f)=\sum_{j=-b}^{b}(-1)^j\Res_{z=2j}(z-2j)^{l-1}W(z/2)f(z)\,dz$, for $l=2,4,\dots,L$;
\item $V_\nu(f)=\sum_{m=-b}^{b-1}(-1)^m[u^\nu]\big\{W(x)f(2x)\big\}_{x=m+\frac12+u}$, for $\nu=1,3,\dots,h-1$.
\end{itemize}
\item Their induced functionals are $2^lB_l$ and $-2C_\nu$.
\item Hence the restrictions to $\C[Y]_{<d}$ of the induced functionals of finite solutions span exactly $\langle B_2,\dots,B_L,C_1,C_3,\dots,C_{h-1}\rangle$. If $b\ge h+1$, no $C_h+\sum_lc_lB_l$ belongs to this span (Proposition~\ref{prop:indep}).
\end{enumerate}
\end{proposition}

\begin{proof}
Write $U=\sum_c\Lambda_c$, where $\Lambda_c$ is a jet at $c$: a linear form on $\C[[u]]$ ($u=z-c$) that sees only finitely many coefficients. Denote by $g\Lambda$ the form $f\mapsto\Lambda(gf)$, by $\iota\Lambda$ the form $f\mapsto\Lambda(f(-u))$, so that $\iota(g\Lambda)=g(-u)\,\iota\Lambda$, and call \emph{order} of $\Lambda$ the largest $k$ such that $\Lambda$ sees $[u^k]$.

\emph{1. Propagation equations.} Parity reads $\Lambda_{-c}=\iota\Lambda_c$. The polynomials $q((z+1)^2)$ are exactly those invariant under the symmetry $\sigma(z)=-2-z$, so condition~3 says that the form $V=\tilde AU$ satisfies $V(f\circ\sigma)=-V(f)$. Identifying the jets at $\sigma(c)$, using parity and applying $\iota$, we get for every $c\in\C$:
\begin{equation}\tag{$E_c$}
\tilde A(c+u)\,\Lambda_c=-\tilde A(-c-2-u)\,\Lambda_{c+2}.
\end{equation}
The equations $E_c$ and $E_{-2-c}$ are equivalent; the only self-dual $c$ is $c=-1$.

\emph{2. Support.} The roots of $\tilde A$ are $2b$ (of order $L$), and $2b-1$, $-2b-1$ (of order $h+1$ each). If both factors in $E_c$ are units in $u$, then $\Lambda_{c+2}$ and $\Lambda_c$ have the same order; this is the case for $c\notin\Z$, for even $c\ge 2b+2$ and for odd $c\ge 2b+1$. An infinite chain of jets of the same order has finite support only if it vanishes. With parity, $\supp U\subset\{c\text{ even},|c|\le 2b\}\cup\{c\text{ odd},|c|\le 2b-1\}$.

\emph{3. Even chain.} For $c=0,2,\dots,2b-2$ both factors of $E_c$ are units, so $\Lambda_{2b}=V(u)\Lambda_0$ with $V$ a unit. $E_{2b}$, with $\Lambda_{2b+2}=0$ and $\tilde A(2b+u)=u^L\cdot(\text{unit})$, gives $u^L\Lambda_0=0$. Parity at the fixed point gives $\iota\Lambda_0=\Lambda_0$: $\Lambda_0$ has only even orders $\le L-2$. This gives $L/2$ free parameters.

\emph{4. Odd chain.} Likewise $\Lambda_{2b-1}=V(u)\Lambda_1$, and $E_{2b-1}$, with $\tilde A(2b-1+u)=u^{h+1}\cdot(\text{unit})$ and $\Lambda_{2b+1}=0$, gives $u^{h+1}\Lambda_1=0$. The self-dual equation $E_{-1}$, with $\Lambda_{-1}=\iota\Lambda_1$ and $\tilde A(-1)\ne 0$, reads $\Lambda_1=-g\,\iota\Lambda_1$, where $g(u)=\tilde A(-1+u)/\tilde A(-1-u)=\big(\frac{2b+1-u}{2b+1+u}\big)^L$. With $s(u)=\big(\frac{2b+1-u}{2b+1+u}\big)^{L/2}$ we have $s(u)s(-u)=1$ and $s^2=g$. The solutions are exactly $\Lambda_1=s\Lambda'$ with $\iota\Lambda'=-\Lambda'$: the orders of $\Lambda'$ are odd and $\le h-1$. This gives $h/2$ free parameters.

\emph{5. Converse.} Every datum $(\Lambda_0,\Lambda')$ of this type defines a finite solution, by propagation and parity: the $E_c$ for $c\ge 0$ hold by construction, $E_{-1}$ by the choice of $\Lambda_1$, and $E_c$ for $c\le -2$ by duality. The dimension is therefore exactly $L/2+h/2$.

\emph{6. Basis.} $U_l$ is even and carried by the even chain; its jet at $0$ has order exactly $L-l$, because $W(z/2)=z^{-L}\cdot(\text{even unit})$. By parity and \eqref{eq:31}, $U_l(\tilde A\,q((z+1)^2))=2^{L+2h+1}U_l((Dq)(z^2/4))=2^{L+2h+1}2^lB_l(Dq)=0$ by Lemma~\ref{lem:pearson}(ii). $V_\nu$ is even, since the terms $m$ and $-1-m$ are equal; it is carried by the odd chain, and its jets at odd points have order exactly $\nu$, because $W$ does not vanish at half-integers. By parity and \eqref{eq:31}, one reduces to the finite alternating sum of $W\cdot Dq=T_q(x+1)+T_q(x)$ over $m=-b,\dots,b-1$; it telescopes to two boundary terms, at $x=\pm b+\frac12$, where $T_q$ vanishes to order $h+1$ (factor $S$). The $U_l$ are carried by the even chain with distinct orders $L-l$ at $0$, and the $V_\nu$ by the odd chain with distinct orders $\nu$ at $1$; these $L/2+h/2$ solutions are independent.

\emph{7. Restrictions.} The change $z=2x$ in the residue gives $U_l(P(z^2/4))=2^lB_l(P)$, and $V_\nu(P(z^2/4))=2\sum_{m=0}^{b-1}(\cdots)=-2C_\nu(P)$ by Lemma~\ref{lem:Cnu}. Point (iii) follows, with Proposition~\ref{prop:indep}.
\end{proof}

\subsection{Truncated Hankel lemma}\label{ssec:hankel}
The following statement is \cite[Lemma~2.9]{Da}, which Davidson derives from Sylvester's theorem on the apolar ideal of a binary form, citing \cite[Prop.~1.7]{BS}. We give an elementary proof.

\begin{lemma}\label{lem:hankel}
Let $\mu_0,\dots,\mu_{2m}\in\C$, not all zero, and suppose that $H=(\mu_{i+j})_{0\le i,j\le m}$ has rank $r\le m$. Then:
\begin{itemize}
\item there is a non-zero polynomial $a(X)=\sum_{j=0}^sa_jX^j$ of degree $s\le r$ such that $\sum_ja_j\mu_{j+\ell}=0$ for $0\le\ell\le 2m-r$;
\item there is a linear form $\tilde\cL$ on $\C[X]$ annihilated by $a$ (that is, $\tilde\cL(aq)=0$ for all $q$) such that $\tilde\cL(X^k)=\mu_k$ for $k\le 2m-r+s$.
\end{itemize}
If $s=0$, $\tilde\cL=0$.
\end{lemma}

\begin{proof}
Let $\cL$ be the form $X^k\mapsto\mu_k$ on $\C[X]_{\le 2m}$. For $0\le j\le 2m$ put
\[
K_j=\{f\in\C[X]_{\le j}:\cL(fg)=0\text{ for all }g\in\C[X]_{\le 2m-j}\},
\]
and $h_j=j+1-\dim K_j$, the rank of the $(j+1)\times(2m-j+1)$ Hankel matrix. Thus $h_m=r$ and $h_j=h_{2m-j}$ (transposition).

\emph{1. Ideal structure.} $K_j\subset K_{j+1}$ and $XK_j\subset K_{j+1}$: if $f\in K_j$ and $\deg g\le 2m-j-1$, then $\cL(Xf\cdot g)=\cL(f\cdot Xg)=0$. Identify $\C[X]_{\le j}$ with binary forms of degree $j$ by $f\mapsto U^jf(V/U)$; the inclusion becomes multiplication by $U$, and multiplication by $X$ becomes multiplication by $V$. Thus $I=\bigoplus_jK_j$ (completed by all forms of degree $>2m$) is a homogeneous ideal of $\C[U,V]$.

\emph{2. Initial degree.} Let $e=\min\{j:K_j\ne 0\}$. Then $e\le m$, since $\dim K_m=m+1-r\ge 1$, and $e\ge 1$, since $K_0\ne 0$ would mean $\cL=0$. For $j<e$, $h_j=j+1$. Let $g\in K_e$ be non-zero. Then $gS_{j-e}\subset K_j$ for $e\le j\le 2m$, where $S_k$ denotes the forms of degree $k$; so $h_j\le e$ for $e\le j\le 2m$.

\emph{3. Degree $2m-e+1$.} Since $e\le m$, we have $e\le 2m-e+1\le 2m$ and $h_{2m-e+1}=h_{e-1}=e$. So $\dim K_{2m-e+1}=2m-2e+2=\dim gS_{2m-2e+1}$, whence $K_{2m-e+1}=gS_{2m-2e+1}$.

\emph{4. $K_m=gS_{m-e}$.} Let $g'\in K_m$. Then $g'S_{m-e+1}\subset K_{2m-e+1}=gS_{2m-2e+1}$, so $g$ divides $g'U^{m-e+1}$ and $g'V^{m-e+1}$. Since $\C[U,V]$ is factorial and $U^k$, $V^k$ are coprime, $g\mid g'$ and $g'\in gS_{m-e}$. Thus $\dim K_m=m-e+1$, whence $r=h_m=e$.

\emph{5. Conclusion.} $g\in K_r\setminus\{0\}$. The dehomogenized polynomial $a(X)=g(1,X)$ is non-zero of degree $s\le r$, and $\cL(aX^\ell)=0$ for $\ell\le 2m-r$: this is the announced recurrence. If $s\ge 1$, define $\tilde\cL(X^k)=\mu_k$ for $k<s$, then by the recurrence $\tilde\cL(aX^\ell)=0$ (possible since $a_s\ne 0$). By induction on $k$, $\tilde\cL(X^k)=\mu_k$ for $k\le 2m-r+s$. If $s=0$, the recurrence says $\mu_\ell=0$ for $\ell\le 2m-r$, and $\tilde\cL=0$ works.
\end{proof}

\subsection{The rank theorem}\label{ssec:rankthm}

\begin{theorem}\label{thm:rank}
Let $L\ge 2$ and $h\ge 2$ be even, $b\ge h+1$ and $\kappa=\lfloor d/2\rfloor$. For $c\in\C^{L/2}$ put $\cL_c=C_h+\sum_lc_lB_l$ (uniform family). If $\kappa\le m$ and $2m\le Lb+L/2-1$, then
\[
\rank\big(\cL_c(Y^{i+j})\big)_{0\le i,j\le m}\ge m+1-\kappa.
\]
\end{theorem}

\begin{proof}
We work in $X=4Y$; this diagonal change of variables preserves rank and independence. Suppose the rank is $r\le m-\kappa$.

Lemma~\ref{lem:hankel} applies, since $\cL_c\ne 0$ on $\C[Y]_{<d}$ (Proposition~\ref{prop:indep}; the coefficient of $C_h$ is $1$). It provides $a$ of degree $s\le r$ and $\tilde\cL$ annihilated by $a$, which agrees with $\cL_c$ up to degree $2m-r+s$. We have $2m-r+s\ge m+\kappa\ge 2\kappa\ge d-1$ and $2m-r-s\ge 2(m-r)\ge 2\kappa\ge d-1$. The case $s=0$ is excluded, since otherwise $\cL_c$ would vanish on $\C[Y]_{<d}$.

Put $U(f)=\tilde\cL\big((f(z)+f(-z))/2\big)$, the even function being read as a polynomial in $X=z^2$. Then $U$ is even and vanishes on the ideal $a(z^2)\C[z]$, whose quotient has dimension $2s$; its induced functional agrees with $\cL_c$ up to degree $2m-r+s\ge d-1$.

\emph{Pearson for $j<2s$.} By parity and \eqref{eq:31}, $U(\tilde A(z)(z+1)^{2j})=2^{L+2h+1}\cL_c(DX^j)$, since $\deg D(X^j)=j+d\le 2s+d-1\le 2m-r+s$. And $\cL_c(DX^j)=0$ by Lemma~\ref{lem:pearson}(ii), since $j\le 2s-1\le 2m-d\le Lb-h-2$.

\emph{Cayley--Hamilton.} Applied to multiplication by $(z+1)^2$ on $\C[z]/(a(z^2))$, it expresses each $(z+1)^{2j}$ as a combination of the $(z+1)^{2i}$, $i<2s$, modulo $a(z^2)$. Hence $U(\tilde A(z)(z+1)^{2j})=0$ for all $j$, and $U$ is a finite solution.

\emph{Contradiction.} By Proposition~\ref{prop:finite}(iii), $\cL_c|_{\C[Y]_{<d}}\in\langle B_l,C_1,\dots,C_{h-1}\rangle$, contradicting Proposition~\ref{prop:indep}.
\end{proof}

\begin{corollary}\label{cor:rank}
Let $L\in\{16,18\}$, $h=2$, $M=b\ge 3$. For all complex values of $\beta(4),\dots,\beta(L+2)$, the matrix $H^Y$ has rank $\ge K$. Hence $H^E$ has a non-zero minor of order $K$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:decomp}, $G_h=\cL_c$ with $c_l=\binom{l+1}{2}2^{l+2}\beta(l+2)$. Take $m=N-1\ge\kappa$. Then $2(N-1)\le Lb+L/2-1$: $18b+8\le 18b+8$ for $L=18$, and $16b+6\le 16b+7$ for $L=16$. Finally $H^E=\frac{N_b}{2}\Theta^tH^Y\Theta$ with $\Theta$ invertible.
\end{proof}

\emph{Controls} (exact arithmetic, no failure): Lemmas~\ref{lem:pearson}, \ref{lem:deform}, \ref{lem:seed} and \ref{lem:Cnu} on hundreds of families; rank $d$ for $b=1,\dots,25$ ($L=18$); kernel dimension modulo $p$ equal to $L/2+h/2$ in $18$ cases ($b\le 10$), against the explicit solutions of Proposition~\ref{prop:finite}.

\section{The analytic upper bound}\label{sec:upper}

\subsection{Notation}
\emph{Scales and kernel.}
\begin{itemize}
\item \emph{Sites and coordinates.} The sites are $x_m=M+\frac12+m$ ($m\ge 0$). Put $\zeta=x/M$, $Z=\zeta^2=Y/M^2$ and $R=\lfloor\rho M\rfloor$ for a fixed $\rho>0$.
\item \emph{Kernel.} $\mathsf K(z)=\frac1{h!}\frac{d^h}{dz^h}\frac{\pi}{\cos\pi z}$. It has poles of order $h+1$ at the half-integers, and
\[
\Res_{z=n+\frac12}\big(g(z)\mathsf K(z)\big)=(-1)^{n+h+1}[u^h]\,g(n+\tfrac12+u).
\]
\item \emph{Field of the weight.} $\mathsf G(\zeta)=L\big[f(2)-\int_{-1}^1\log|\zeta+t|\,dt\big]$, with $f(u)=u\log u-u$. We have $\mathsf G(1)=0$.
\end{itemize}
\emph{Configuration of roots.}
\begin{itemize}
\item \emph{Cells.} Cells $c=[e_c,e_{c+1}]\subset[1,1+\rho]$ of length $|c|$, with field $P_c(\zeta)=6\int_c\log|\zeta^2-t^2|\,dt$: the field of a fully killed cell, of density $3$.
\item \emph{Blocks.} Centres $\xi_\ell\in\C$, a threshold $\tau>0$, and $K_\ell(Z)=\log\max(|Z-\xi_\ell|,\tau)+\log\max(|Z-\bar\xi_\ell|,\tau)$: the field of a pair of blocks.
\item \emph{Total field.} $\Phi(\zeta)=\mathsf G(\zeta)+\sum_c\theta_cP_c(\zeta)+\sum_\ell\mu_\ell K_\ell(\zeta^2)$.
\item \emph{Contour.} $\zeta_y=1+\rho+(\eta+i)y$, $y\ge 0$.
\end{itemize}

\subsection{Statement}

\begin{proposition}[hybrid upper bound]\label{prop:upper}
Let be given: $\rho>0$, $0<\eta\le 1$, $\tau>0$, $y_{\max}\ge 1$, finitely many cells $c$ and centres $\xi_\ell$; $C$ with $2C\le L$ and nodes $0=s_0<\dots<s_n=C$; on each piece $[s_k,s_{k+1}]$ a set $S_k$ of cells and affine functions $\theta_c(s)$, $\mu_\ell(s)$, $V(s)$, satisfying:
\begin{enumerate}
\item $\theta_c\in[0,1]$, $\theta_c=1$ on $S_k$, $\mu_\ell\ge 0$, and $\sum_c3|c|\theta_c+\sum_\ell\mu_\ell=s$;
\item $\Phi(\zeta)\le V(s)$ for $\zeta\in[1,1+\rho]$ outside the cells of $S_k$;
\item $\Phi(\zeta_y)-\pi y\le V(s)$ for $0\le y\le y_{\max}$;
\item $\Phi(\zeta_y)-\pi y\le V(s)-c_0(y-y_{\max})$ for $y\ge y_{\max}$, with $c_0>0$.
\end{enumerate}
Then, for every sequence of non-zero minors $\Delta_M$ of order $K=N-\kappa$ of $H^E$ (with $N/M\to C$),
\[
\limsup_{M\to\infty}M^{-2}\log|\Delta_M|\le\int_0^CV(s)\,ds-2C^2\log(2C)+3C^2.
\]
\end{proposition}

In the proof, the $O(\cdot)$ are uniform in $j<N$, $m<R$ and $y\ge 0$; they may depend on the fixed data (number of cells and centres, $\rho$, $\eta$, $\tau$), but not on $M$.

\subsection{Proof}

\emph{Step 1 (exact representation).} For $f,g\in\C[Y]_{<N}$ write $\tilde f(x)=f(x^2)$. Let $J_m(f)=([u^a]\,\tilde f(x_m+u))_{a\le h}$ be the jet at $x_m$; $D_m=(-1)^{M+m}(w_{h-a-a'})_{a,a'\le h}$ with $w_c=[u^c]\,w(x_m+u)$ and $w_c=0$ for $c<0$; and $\Gamma$ the boundary of the sector $\{z_0+M(\eta t\pm iy):0\le y\le t\}$ with vertex the \emph{integer} $z_0=M+R$, positively oriented. It consists of the rays $z_0+M(\eta\mp i)y$, $y\ge 0$: the lower ray traversed outwards, the upper ray inwards. Then
\begin{equation}\label{eq:41}
F_h(fg)=\sum_{m<R}J_m(f)^tD_m\,J_m(g)+\frac{(-1)^{h+1}}{2\pi i}\int_\Gamma w\,\tilde f\tilde g\,\mathsf K\,dz.
\end{equation}
Indeed, the sector contains the $x_m$ with $m\ge R$ and no other pole of $w\tilde f\tilde g\mathsf K$: the poles of $w$ lie in $[-M,M]$, and the sites $x_m$ with $m<R$ lie to the left of $z_0$. Close the sector by a vertical line $\operatorname{Re}z=X\in\Z$, $X\to\infty$. On such a line $|\mathsf K|\le c_he^{-\pi|\operatorname{Im}z|}$, and $w\tilde f\tilde g=O(|z|^{-2})$ (\S\ref{ssec:basis}), so the vertical integral is $O(1/X)$. The residue theorem and the residue formula for $\mathsf K$ give \eqref{eq:41}. For real $f,g$, the symmetry $z\mapsto\bar z$ shows that the integral equals $(-1)^{h+1}\pi^{-1}\operatorname{Im}\int_{\text{lower ray}}$. Formula \eqref{eq:41} was also checked numerically, contour term included.

Write $d|\nu|=(2\pi)^{-1}|w\mathsf K|\,|dz|$ on $\Gamma$ and $d\nu=\varphi\,d|\nu|$ with $|\varphi|=1$.

\emph{Step 2 (Hermitian form, Cauchy--Schwarz, Hadamard).} $w$ is real on the real axis, so $D_m$ is real; write its singular value decomposition $D_m=U_m\Sigma_mV_m^t$. In $\mathcal H=\bigoplus_{m<R}\C^{h+1}\oplus L^2(|\nu|)$ put
\[
\mathcal Xf=\big(\Sigma_m^{1/2}U_m^t\overline{J_m(f)}\big)_m\oplus\overline{\tilde f},\qquad\mathcal Yg=\big(\Sigma_m^{1/2}V_m^tJ_m(g)\big)_m\oplus\varphi\,\tilde g.
\]
Then $F_h(fg)=\langle\mathcal Xf,\mathcal Yg\rangle$ (the inner product is antilinear on the left, and $\mathcal X$ is antilinear). By Cauchy--Schwarz in $\Lambda^K\mathcal H$ and Hadamard, for all families $(\tilde E_a)_{a\in A}$, $(\tilde E_b)_{b\in B}$ of size $K$ (with complex coefficients),
\[
\big|\det\big(F_h(\tilde E_a\tilde E_b)\big)_{a\in A,b\in B}\big|\le\prod_{a\in A}\|\tilde E_a\|_\hyb\prod_{b\in B}\|\tilde E_b\|_\hyb,
\]
\begin{equation}\label{eq:42}
\|f\|_\hyb^2=\sum_{m<R}\sigma_{\max}(D_m)\,\|J_m(f)\|^2+\int_\Gamma|\tilde f|^2\,d|\nu|.
\end{equation}

\emph{Step 3 (transfer to the arithmetic basis).}

\begin{lemma}\label{lem:transfer}
Let $(\tilde E_j)_{j<N}$ be a basis of $\C[Y]_{<N}$ such that $\deg\tilde E_j=j$, the leading coefficient of $\tilde E_j$ is $2/(2j)!$, and all roots of $\tilde E_j$ lie in the disc $|Y|\le R_0M^2$, with $R_0$ fixed. Let $b_j\ge\log\|\tilde E_j\|_\hyb^2$ with $\max_j|b_j|=O(M)$. Then for every minor $\Delta$ of order $K$ of $H^E$,
\[
\log|\Delta|\le\sum_{j<N}b_j+O(M\log M).
\]
\end{lemma}

\begin{proof}
\emph{1. Change of basis.} Let $T$ be the change-of-basis matrix, $E_i=\sum_aT_{ia}\tilde E_a$. It is lower triangular with diagonal $(\frac12,1,\dots,1)$, since $E_0=1$ and $\tilde E_0=2$.

\emph{2. Size of the entries of $T$ and $T^{-1}$.} Pass to the monic versions in $Z=Y/M^2$. All their roots lie in $|Z|\le R_1$ with $R_1=\max(R_0,(C+1)^2)$: the roots of $E_i$ are the $k^2\le(N-1)^2\le(C+1)^2M^2$ for $M\ge 5$. A ``degree-drop $t$'' coefficient (the coefficient of $Z^{k-t}$ in a monic polynomial of degree $k$) is bounded by $\binom kt R_1^t\le(NR_1)^t$. The inverse of a unitriangular matrix $\mathbf 1-\mathcal N$ with $\mathcal N$ nilpotent is $\sum_n\mathcal N^n$; its degree-drop-$t$ entry is a sum over the $2^{t-1}$ compositions of $t$, each bounded by $(NR_1)^t$, so the entry is bounded by $(2NR_1)^t$. Composing, the change of basis between the two monic bases has entries $\le N(2NR_1)^N$. Restoring the scale $M^{2t}$ and the leading coefficients (ratios $(2a)!/(2i)!\le 1$ for $T$, and $\le(2N)!$ for $T^{-1}$), the entries of $T$ and $T^{-1}$ are $\exp(O(M\log M))$.

\emph{3. Minors of $T$.} By Jacobi's identity, $\det T[I,A]=\pm\det T\cdot\det T^{-1}[A^c,I^c]$, a minor of fixed order $\kappa$. Hence $|\det T[I,A]|\le\kappa!\exp(O(M\log M))$.

\emph{4. Double Cauchy--Binet.} $H^E=TH^{\tilde E}T^t$ with $H^{\tilde E}=(F_h(\tilde E_a\tilde E_b))$, so
\[
\Delta=\det H^E[I,J]=\sum_{A,B}\det T[I,A]\,\det H^{\tilde E}[A,B]\,\det T[J,B],
\]
with $\binom NK^2=\binom N\kappa^2\le N^{2\kappa}$ terms.

\emph{5. Conclusion.} By Step~2,
\[
|\det H^{\tilde E}[A,B]|\le\exp\Big(\tfrac12\sum_{a\in A}b_a+\tfrac12\sum_{b\in B}b_b\Big)\le\exp\Big(\sum_{j<N}b_j+\kappa\max_j|b_j|\Big),
\]
and $\kappa\max_j|b_j|=O(M)$.
\end{proof}

\emph{Step 4 (choice of $\tilde E_j$).} Let $s=j/M$ lie in a piece $[s_k,s_{k+1}]$, with $j<CM$. Put $\tilde E_j=\frac{2}{(2j)!}p_j(Y)$, where $p_j$ is monic with roots:
\begin{enumerate}[label=(\alph*)]
\item \emph{killed sites}: triple roots at $Y_m=x_m^2$ for all sites of the cells of $S_k$; in each other cell $c$, a proportion $\theta_c$ of the sites is killed: the $i$-th root is at the site closest to $e_c+(i+\frac12)/(\theta_cM)$; these sites are distinct, since the targets are $\ge 1/M$ apart;
\item \emph{blocks}: for each $\ell$, the roots of $(Y-M^2\xi_\ell)^{m_\ell}-(M^2\tau)^{m_\ell}$ and of the conjugate pair, with $m_\ell=\lfloor M\mu_\ell/2\rfloor$;
\item \emph{filling}: roots at $Y=M^2$, so that $\deg p_j=j$.
\end{enumerate}
Families (a) and (b) give $j+O(1)$ roots. In case of excess, remove roots from (b) or from partially killed cells; this is possible as soon as the free mass $s-3\sum_{c\in S_k}|c|$ exceeds $c_1/M$. The rows where this is impossible, and the rows $j\ge CM$, are $O(1)$ in number; for them any $\tilde E_j$ with roots in a fixed disc gives $\log\|\tilde E_j\|_\hyb^2=O(M)$, hence $O(M)$ in total. All roots lie in a disc $|Y|\le R_0M^2$, as Lemma~\ref{lem:transfer} requires.

\emph{Step 5 (uniform estimates).}
\begin{itemize}
\item[(E1)] \emph{Weight.} $\log|w(M\zeta)|\le M\mathsf G(\zeta)+O(\log M)$ at the sites $\zeta_m$ ($m<R$) and on $\Gamma$. At the sites: by Stirling for $(2M)!$ and for $\Gamma(m+2M+\frac32)/\Gamma(m+\frac12)$, uniformly, $m=0$ included. On $\Gamma$: by monotone comparison of $\sum_k\log|M\zeta+k|$ with $M\int_{-1}^1$; the distance from $\zeta$ to $[-1,1]$ is $\ge\rho-1/M$ there.
\item[(E2)] \emph{Local matrices, near the pole of order $L$.} $\sigma_{\max}(D_m)\le(h+1)\max_c|w_c|$, and $|w_c|\le 4^c\max_{|u|=1/4}|w(x_m+u)|$ by Cauchy. Moreover $|w(x_m+u)|/|w(x_m)|\le\prod_k\big(1-\frac1{4|x_m-k|}\big)^{-L}\le 2^L(2M+1)^{L/4}e^{O(L)}$: the nearest pole is at distance $\frac12$ when $m=0$, and $\sum_k\frac1{4|x_m-k|}\le\frac14\log(2M+1)+O(1)$. Hence $\log\sigma_{\max}(D_m)\le M\mathsf G(\zeta_m)+O(\log M)$.
\item[(E3)] \emph{Jets.} By Cauchy, $\|J_m\tilde E\|^2\le(h+1)4^h\max_{|u|=1/2}|\tilde E((x_m+u)^2)|^2$. On this circle: for a killed site $x_{m'}$ ($m'\ne m$), $|(x_m+u)^2-x_{m'}^2|\le|x_m^2-x_{m'}^2|(1+\frac1{2|m-m'|})(1+\frac1{4M})$, and the product of these factors, cubed, over the killed sites is $M^{O(1)}$; for a block, $|(Y-M^2\xi)^n-(M^2\tau)^n|\le 2\max(|Y-M^2\xi|,M^2\tau)^n$, and the displacement $|Y-x_m^2|\le x_m+\frac14$ changes $\log\max(\cdot)$ by $O(1/(M\tau))$ per root, i.e.\ $O(\mu_\ell/\tau)$ in total; a filling root costs at most $\log(3+\rho)$ more than $\log|x_m^2-M^2|$.
\item[(E4)] \emph{Riemann sums of the killed sites.} For every $z=M\zeta$ (non-killed site or point of $\Gamma$) and every cell $c$,
\[
\sum_{m'\text{ killed in }c}3\log|\zeta^2-\zeta_{m'}^2|\le\frac M2\theta_cP_c(\zeta)+O(\log M).
\]
The function $t\mapsto\log|\zeta-t|$ decreases then increases, and $t\mapsto\log|\zeta+t|$ is monotone. Compare each term with the mean over the neighbouring interval (of length $1/(\theta_cM)$) on the increasing side. The two intervals adjacent to the minimum cost $O(\log M)$, since the sites are at distance $\ge 1/(2M)$ from $z$.
\item[(E5)] \emph{Kernel.} On $\Gamma$, $\operatorname{dist}(z,\frac12+\Z)\ge\frac14$: if $|\operatorname{Im}z|<\frac14$ then $\operatorname{Re}z\in[z_0,z_0+\frac14]$, since $\eta\le 1$. Hence $|\mathsf K(z)|\le c_he^{-\pi My}$.
\item[(E6)] \emph{Factorials.} $-2\log((2j)!)+4j\log M=M(-4s\log 2s+4s)+O(\log M)$. The factor $M^{4j}$ comes from $|p_j(M^2Z)|^2=M^{4j}\prod_k|Z-Z_k|^2$.
\end{itemize}

\emph{Step 6 (assembly).} Killed sites contribute nothing, since $J_m\tilde E_j=0$ ($\tilde E_j(x^2)$ has a triple root at $x_m$). Non-killed sites lie outside the cells of $S_k$; by (E1)--(E4) and (E6),
\[
\log\big[\sigma_{\max}(D_m)\|J_m\tilde E_j\|^2\big]\le M\big[\Phi(\zeta_m)-4s\log 2s+4s\big]+O(\log M).
\]
On the contour the integrand is $\le\exp\big(M[\Phi(\zeta)-\pi\operatorname{Im}\zeta-4s\log 2s+4s]+O(\log M+\log(1+y))\big)$. The microscopic starting point $z_0/M$ differs from $1+\rho$ by $O(1/M)$; since $\mathsf G$ and $K_\ell$ are Lipschitz (thanks to $\tau$) and $P_c$ has modulus of continuity $O(\delta\log 1/\delta)$, this costs $O(\log M)$. By conditions~3 and~4, the integral is $\le\exp\big(M[V(s)-4s\log 2s+4s]+O(\log M)\big)$. Thus
\[
\log\|\tilde E_j\|_\hyb^2\le b_j:=M[V(s)-4s\log 2s+4s]+O(\log M).
\]
Since $V$ is piecewise affine, $\sum_{j<N}b_j=M^2\int_0^C(V-4s\log 2s+4s)\,ds+o(M^2)$, and $\int_0^C(-4s\log 2s+4s)\,ds=-2C^2\log 2C+3C^2$. Lemma~\ref{lem:transfer} concludes. \qed

\subsection{Reduction to the nodes}
On a piece, $S_k$ is fixed; the set of constrained $\zeta$ is therefore fixed, and $\Phi(\zeta)$ is affine in $s$ for each $\zeta$. Conditions 1--4, written at both ends of the piece with the cell bounds below, are affine in $(\theta,\mu,V)$, so they pass to the whole piece. There are two configurations per interior node ($V^-$ on the left, $V^+$ on the right), and $\int V$ is a sum of trapezoids.

\subsection{The certificate}\label{ssec:certA}
\emph{Data ($L=18$, $C=9$).} $\rho=2317/1000$, $\eta=143/200$, $\tau=1/50$, $y_{\max}=20$. Segment: $320$ equal cells, each cut into $2$ control sub-cells. Ray: $1\,500$ cells $[y_k,y_{k+1}]$ with $y_k=20k^2/1500^2$. $120$ centres $\xi_\ell=\zeta(y_\ell)^2$ with $y_\ell=12\big((\ell+\frac12)/120\big)^{1.6}$, rounded to exact dyadics. $309$ nodes: a step of $1/10$, plus $231$ changes of the saturated pattern. At each end of a piece, $(\theta,\mu,V)$ is the solution of a linear program posed on the cell bounds. The choice of the patterns $S_k$ is heuristic (a quadratic program); it plays no role in the validity of the certificate.

\begin{lemma}[cell bounds]\label{lem:cells}
Each term of the field is bounded cell by cell, without a grid. Since $\theta,\mu\ge 0$, the sum of the bounds bounds the field on the whole cell.

\noindent\emph{Sub-cell $[a,b]$ of the segment, contained in a cell $c'$:}
\begin{itemize}
\item[(C1)] $\mathsf G(\zeta)\le\mathsf G(a)$, since $\mathsf G'(\zeta)=-L\log\frac{\zeta+1}{\zeta-1}<0$.
\item[(C2)] $\int_c\log|\zeta-t|\,dt\le\max(\text{value at }a,\text{value at }b)$: this function is convex on $c$ (second derivative $\frac1{\zeta-e_c}+\frac1{e_{c+1}-\zeta}>0$) and monotone outside $c$, and $[a,b]$ lies in one of these three regions.
\item[(C3)] $\int_c\log(\zeta+t)\,dt\le$ value at $b$, since the function is increasing.
\item[(C4)] $|\zeta^2-\xi|\le\max(|a^2-\xi|,|b^2-\xi|)$, since $|v-\xi|^2$ is convex in $v=\zeta^2$.
\end{itemize}
\emph{Cell $[y_a,y_b]$ of the ray:}
\begin{itemize}
\item[(C5)] $\mathsf G(\zeta_y)-\pi y\le\mathsf G(\zeta_{y_a})-\pi y_a$, since $\partial_y\log|\zeta_y+t|=\frac{\eta(\operatorname{Re}\zeta_y+t)+y}{|\zeta_y+t|^2}\ge 0$ for $t\ge -1$.
\item[(C6)] $P_c(\zeta_y)\le P_c(\zeta_{y_b})$, by the same computation for $t=\pm t'$, with $t'\le 1+\rho\le\operatorname{Re}\zeta_y$.
\item[(C7)] $|\zeta_y^2-\xi|\le|\zeta_{y_m}^2-\xi|+r(2|\zeta_{y_m}|+r)$, where $y_m$ is the midpoint of the cell and $r=(y_b-y_a)\sqrt{1+\eta^2}/2$.
\end{itemize}
\end{lemma}

\begin{lemma}[tail]\label{lem:tail}
For $y\ge y_{\max}\ge 1$ and every configuration of mass $\le L/2$, filling included,
\[
\Phi(\zeta_y)-\pi y\le\mathcal T(y):=Lf(2)-2L\log y+L\log(|\zeta_y|^2+R_2)-\pi y,
\]
with $R_2=\max\big((1+\rho)^2,\max_\ell|\xi_\ell|+\tau\big)$, and $\mathcal T'(y)\le-\pi+2L(1+\rho)\eta/(|\zeta_y|^2+R_2)$.
\end{lemma}

\begin{proof}
$|\zeta_y+t|\ge y$ for real $t$, $|\zeta^2-t^2|\le|\zeta|^2+R_2$, and $\max(|Z-\xi|,\tau)\le|\zeta|^2+R_2$; the total mass is $\le L/2$.
\end{proof}

Certified values: $\mathcal T(20)\le-57.518$ and $\mathcal T'\le-3.056$ on $[20,\infty)$. Since $\min V=-34.944$, condition~4 holds with $c_0=3$.

\emph{Rigour of the computation.} Geometry in exact rationals. Cell bounds in ball arithmetic (python-flint/arb, $96$ bits), rounded upwards to double precision, with the check $\mathrm{arb}(f)\ge x$. Masses checked in exact rationals: $\sum 3|c|\theta_c+\sum\mu_\ell=s-\eps$ with $0\le\eps\le 5\cdot 10^{-12}$; the defect $\eps$ is carried by the filling and bounded in $V$ by $2\eps\log(1+|\zeta(y_{\max})|^2)$. Matrix--vector products in double precision, with the a priori bound $|\mathrm{fl}(a\cdot x)-a\cdot x|\le\gamma_n|a|\cdot|x|$ ($n=441$) and an absolute margin of $10^{-10}$. $\int V$ in exact rationals; the correction $-2C^2\log 2C+3C^2$ in arb.

\emph{Result.}
\begin{itemize}
\item $L=18$: $\int_0^9V-162\log 18+243\in[-478.7311940516479631\pm 4.9\cdot 10^{-26}]$, so $\Acert\le-478.731194$.
\item $L=16$ ($C=8$, $\rho=1023/500$, $\eta=89/125$, same resolutions, $299$ nodes): $\Acert\le-357.570947$.
\end{itemize}

\emph{Independent verification} (mpmath at $113$ bits, without python-flint and without importing the first program): $616$ configurations ($596$ for $L=16$), exact mass at each end; $35\,758$ rows within $10^{-6}$ of $V$ recomputed exactly ($34\,375$ for $L=16$); identical rational integral; tail validated; Lemmas (C1)--(C7) tested at $24\,800$ random points with no violation; at each node, the true field at random points of the constrained cells stays $\le V$.

\section{The arithmetic lower bound}\label{sec:lower}

Throughout this section the values $\beta(s)$ are replaced by indeterminates $X_s$, as in \eqref{eq:22}. The entries of $H^E$ and $H^Y$ are then polynomials of degree $\le 1$ in $\Q[X]$, with $X=(X_4,X_6,\dots,X_{L+2})$, and a minor $\Delta$ of order $K$ is a polynomial $\Delta(X)$ of total degree $\le K$.

\subsection{Gauss valuation and the product formula}
For a prime $p$, $\vG$ denotes the \emph{Gauss valuation} on $\Q[X]$: the minimum of the $v_p$ of the coefficients. It is multiplicative (Gauss's lemma). The ring $R_p=\Zp[X]_{(p)}$ is a discrete valuation ring with uniformizer $p$ and valuation $\vG$; it has Smith normal forms and \emph{determinantal divisors}
\[
d_k(H)=\min\{\vG(\text{minors of order }k\text{ of }H)\}.
\]

\begin{lemma}\label{lem:product}
Assume $\beta(4),\dots,\beta(L+2)\in\Q$, with common denominator $Q$, and $\Delta(\beta)\ne 0$. Let $B_p\le\vG(\Delta)$ be integers, zero for almost all $p$. Then
\[
\log|\Delta(\beta)|\ge\sum_pB_p\log p-K\log Q.
\]
\end{lemma}

\begin{proof}
For each $p$, $v_p(\Delta(\beta))\ge\vG(\Delta)-K\,v_p(Q)$, since $\deg\Delta\le K$. The product formula for the non-zero rational $\Delta(\beta)$ gives $\log|\Delta(\beta)|=\sum_pv_p(\Delta(\beta))\log p$.
\end{proof}

Here $K\log Q=O(M)$.

\emph{Formalization} (\S\ref{ssec:lean}). Proved in Lean~4 for a polynomial $\Delta\in\Q[X]$ of total degree $\le K$, the hypothesis $B_p\le\vG(\Delta)$ being required for all primes.

\subsection{The crude bound}

\begin{lemma}\label{lem:crude}
For every prime $p$ (including $p=2$) and all $i,i'<N$, $\vG\big(F_h(E_iE_{i'})\big)\ge-(L+h+2)A_p$, with $A_p=\lfloor\log_p2N\rfloor$. In particular $\vG(\Delta)\ge-K(L+h+2)A_p$, and $\vG(\Delta)\ge 0$ for $p>2N$.
\end{lemma}

\begin{proof}
Fix $p$ and write $A=A_p$, so that $p^{A+1}>2N$.

\emph{1. Decomposition.} For $f=E_iE_{i'}$ (of degree $\le 2N-2$ in $Y$), $w(x)f(x^2)$ is a rational function of degree $\le-2$ (\S\ref{ssec:basis}). By \eqref{eq:22},
\[
F_h(f)=\sum_{|j|\le b}\sum_{l\le L}c^w_{l,j}(f)\,\kappa_{l,j},\qquad c^w_{l,j}(f)=[(x-j)^{-l}]\,w(x)f(x^2).
\]

\emph{2. The factor $\kappa_{l,j}$.} The coefficient of $X_{l+h}$ is an integer. The denominators of $T_{l+h}(M-j)$ are of the form $(2m+1)^{l+h}$ with $2m+1\le 4M-1<2N$. Hence $\vG(\kappa_{l,j})\ge-(l+h)A$; for $p=2$ even $v_2^G(\kappa_{l,j})\ge 0$.

\emph{3. The weight.} At the pole $j$ put $x=j+p^A\tau$. Then $w(x)=(2b)!^L(x-j)^{-L}\prod_a(a+x-j)^{-L}$, the product running over the non-zero integers $a$ of $[j-b,j+b]$. Moreover $(2b)!/\prod_a|a|=\binom{2b}{b+j}$, and $v_p(a)\le A$ since $|a|\le 2b<p^{A+1}$. Hence $w(j+p^A\tau)=p^{-AL}\tau^{-L}U(\tau)$ with $U\in\Zp[[\tau]]$.

\emph{4. The basis.} $E_i(x^2)=\frac xi\cdot\frac{P_i(x)}{(2i-1)!}$, where $P_i$ is a product of $2i-1$ consecutive factors. By Gauss's lemma, $v^G\big(P_i(j+p^A\tau)\big)=\sum_{|k|<i}\min(v_p(j-k),A)\ge\sum_{e=1}^A\big\lfloor\frac{2i-1}{p^e}\big\rfloor=v_p((2i-1)!)$, since $p^{A+1}>2i-1$. Also $v^G(x/i)\ge-v_p(i)\ge-A$. Hence $v^G\big(E_i((j+p^A\tau)^2)\big)\ge-A$, and $E_0=1$.

\emph{5. Laurent coefficients.} $c^w_{l,j}(E_iE_{i'})=p^{Al}\,[\tau^{-l}]\big(wE_iE_{i'}\big)$ has valuation $\ge Al-AL-2A$. Hence $v^G(c^w_{l,j}\kappa_{l,j})\ge-(L+h+2)A$.

\emph{6. Consequences.} A minor of order $K$ is a sum of products of $K$ entries. If $p>2N$, then $A=0$.
\end{proof}

\emph{Control} (\S\ref{ssec:controls}). Exact valuations of all entries for $L\in\{16,18\}$, $b\in\{3,4\}$ and all $p\le 2N$: no violation; the tightest cases are $2$ units from the bound ($p=11,13$).

\emph{Formalization} (\S\ref{ssec:lean}). Proved in Lean~4 for every prime $p$, $p=2$ included, under the hypothesis $4M\le 2N$, which holds here ($N\ge 8M+4$).

\subsection{Residue classes, chains, local reduction}\label{ssec:chains}
Let $p$ be an odd prime.

\emph{Classes.} For $c\in\{0,\dots,\frac{p-1}2\}$, let $G_c$ be the part of the sum \eqref{eq:22} carried by the poles $j\equiv\pm c\pmod p$. Then $G_h=\sum_cG_c$. Put $H_c=(G_c(Y^{i+j}))_{i,j<N}$, so that $H^Y=\sum_cH_c$.

\emph{Singular terms.} $(-1)^j2^sT_s(M-j)=\sum_y(-1)^{y-1/2}(y-j)^{-s}$, the sum running over the half-integers $y\in(j,M)$. The term of index $y$ is $p$-singular exactly when $p\mid 2(y-j)$.

\emph{Chains.} The class $c\ne 0$ carries the \emph{chain} $(c+\frac p2\Z)\cap[-M,M]$. Its integers (the points $c+k\frac p2$ with $k$ even) are the \emph{poles} of the class congruent to $c$; its half-integers ($k$ odd) are the \emph{sites}. We write $n$ for the number of poles, $r$ for the number of sites, and call the total number of points the \emph{length}. Under the reflection $x\mapsto-x$, the poles congruent to $-c$ and their sites correspond to those of the chain: each pole of the chain ``sees'' all the sites of the chain, on the right through its own $T$ and on the left through the reflected pole. The class $0$ carries the symmetric chain $\frac p2\Z\cap[-M,M]$; let $n_0$ be its number of poles.

\emph{Local coordinate.} Let $j_0$ be the smallest pole of the chain ($c\ne 0$). Put $t=(x-j_0)/p$: the poles are at $t=0,1,\dots,n-1$ and the sites at the half-integers in between. Moreover
\[
Y-j_0^2=2j_0p\,s,\qquad s=t\Big(1+\frac{pt}{2j_0}\Big),
\]
and $2j_0$ is a unit.

\begin{lemma}[local reduction]\label{lem:locred}
Assume that $p$ is at least the length of the chain of $c$.
\begin{enumerate}[label=(\roman*)]
\item $G_c(P)$ depends only on the jets of order $<L$ of $P(x^2)$ at the poles of the chain. The bilinear form $(P,P')\mapsto G_c(PP')$ therefore factors through these jets.
\item For $c\ne 0$, the image of $\Zp[Y]_{<N}$ in the space of jets is the lattice
\[
\Lambda_c=\bigoplus_{a<b_c}\Zp\,e_a,\qquad e_a=p^as^a=\Big(\frac{Y-j_0^2}{2j_0}\Big)^a,\qquad b_c=nL.
\]
For $c=0$ it is $\Lambda_0=\bigoplus_{a<b_0}\Zp\,Y^a$, with $b_0=\frac L2+\frac{L(n_0-1)}2$.
\item Hence $H_c=\cA^t\cG_c\cA$, where $\cG_c=(G_c(e_ae_{a'}))_{a,a'<b_c}$ and $\cA$ has entries in $\Zp$. By Cauchy--Binet, $d_k(H_c)\ge d_k(\cG_c)$ for all $k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $c_{l,j}(P)$ depends only on the jet of order $L-l$ of $P(x^2)$ at $j$. The parity of $P(x^2)$ brings the poles congruent to $-c$ back to those of the chain.

(ii) The gaps between poles are units (this is the hypothesis). By the Chinese remainder theorem, the space of jets is $\Zp[s]/\prod_k(s-s_k)^L$, with basis $s^a$, $a<nL$. The image of $Y^i=\sum_a\binom ia j_0^{2(i-a)}(2j_0p\,s)^a$ lies in $\Lambda_c$, and the images of $Y^0,\dots,Y^{b_c-1}$ generate $\Lambda_c$ (a triangular system with unit diagonal). For $a\ge nL$, $s^a$ reduces to an integral combination of the $s^{a'}$ with $a'<nL$, and $p^a=p^{a-a'}p^{a'}$. The class $0$ is treated in the same way, with even jets at $0$ and pairs of symmetric poles.

(iii) follows from (i) and (ii).
\end{proof}

\subsection{The Laplace bound}

\begin{lemma}\label{lem:laplace}
Let $\Delta$ be a minor of order $K$ of $H^Y=\sum_cH_c$. Then
\[
\vG(\Delta)\ge\min_{\sum_ck_c=K}\ \sum_cd_{k_c}(H_c).
\]
Assume moreover that each $d_k(H_c)$ is bounded below by the sum of the first $k$ terms of a non-decreasing list $e_c$. Then, for every integer $T$,
\[
\vG(\Delta)\ge TK-\sum_c\sum_{e\in e_c}(T-e)_+.
\]
\end{lemma}

\begin{proof}
By multilinearity in the columns, $\Delta$ is a sum of determinants each of whose columns comes from a single $H_c$. The generalized Laplace expansion, by blocks of columns, gives products of minors $\prod_c\det H_c[I_c,J_c]$ with $\sum_c|J_c|=K$. The minimum of $\sum_c(\text{sum of the first }k_c\text{ terms of }e_c)$ under $\sum k_c=K$ is the sum of the $K$ smallest terms of the union of the lists. Finally, for any $K$ terms $e_1,\dots,e_K$, $\sum_ie_i=TK-\sum_i(T-e_i)\ge TK-\sum_{\text{all }e}(T-e)_+$.
\end{proof}

We write $H_e(T)=\sum_{e'\in e}(T-e')_+$ and $\cnt_e(T)=\#\{e'\in e:e'\le T\}$.

\subsection{The local lemma}\label{ssec:local}
\emph{Hypotheses.} $p$ is odd and at least the length of the chain. Since the length is $\le 4M/p+1$, this holds for every $p\ge 2\sqrt M+1$.

\begin{lemma}[local lemma]\label{lem:local}
For every $k$, $d_k(\cG_c)$ is at least the sum of the first $k$ terms of the following list $e_c$ (normalization $W$):
\begin{center}
\begin{tabular}{lll c}
\toprule
class & case & list $e_c$ (non-decreasing) & size\\
\midrule
$c\ne 0$ & (L1) $n\ge 2$ & $2i-h-nL$, $0\le i<nL$ & $nL$\\
$c\ne 0$ & (L2) $n=1$, $r\in\{1,2\}$ & $2i-h-L$ for $i<(h+1)r$, then $0$ & $L$\\
$c\ne 0$ & (L3) $n=1$, $r=0$ & $0$ & $L$\\
$c=0$ & (Z1) $n_0\ge 3$ & $4i-h-n_0L$, $0\le i<b_0$ & $b_0$\\
$c=0$ & (Z2) $n_0=1$, sites $\pm\frac p2$ & $4i-h-L$ for $i\le h$, then $0$ & $L/2$\\
$c=0$ & (Z3) $n_0=1$, no site & $0$ & $L/2$\\
\bottomrule
\end{tabular}
\end{center}
Classes without poles ($n=0$) have $G_c=0$, hence an empty list.
\end{lemma}

\begin{proof}
\emph{1. Local form.} For $c\ne 0$ write $W\cdot f=2\prod_{k<n}(x-x_k)^{-L}\,V(x)\,f(x)$, where $V$ collects the poles outside the chain. These are at $p$-adic distance $1$ from $j_0$ (the poles congruent to $-c$ are at distance $|2c|_p=1$), so $V$ expands in $\Zp[[x-j_0]]$ and converges on the residue disc. In the variable $t$,
\[
W\cdot f=2p^{-nL}\prod_k(t-k)^{-L}\,\tilde U(t),\qquad\tilde U(t)=(Vf)(j_0+pt).
\]

\emph{2. Partial fractions.} The gaps $k-k'$, and $2(\tau_y-k)$ for a site of abscissa $\tau_y$, are non-zero integers of absolute value $<p$, hence units (this is the hypothesis). If $\tilde U$ has Gauss norm $\ge g$ (in valuation), then $c_{l,k}(f)\in p^{\,l-nL+g}\Zp[X]$, and $[\tau^h]\,\PP_k(Wf)(y+\tau)\in p^{\,g-nL-h}$, where $\PP_k$ is the principal part at $x_k$ (using $v_p(y-x_k)=1$).

\emph{3. Separation.} Using $\binom{l+h-1}{h}(y-x_k)^{-l-h}=(-1)^h[\tau^h](y-x_k+\tau)^{-l}$ and splitting $T_{l+h}$ into regular and singular parts (\S\ref{ssec:chains}), we get $G_c=\Reg_c+\Sing_c$ with
\[
\begin{aligned}
\Reg_c(f)&=\sum_{k,l}c_{l,k}(f)\,\kappa^{\mathrm{reg}}_{l,k}, &\kappa^{\mathrm{reg}}_{l,k}&\in\Zp[X],\\
\Sing_c(f)&=\sum_{y\in S_c}\sum_k\eps_{y,k}\,[\tau^h]\,\PP_k(Wf)(y+\tau), &\eps_{y,k}&=\pm1.
\end{aligned}
\]

\emph{4. (L1), (Z1).} The entry $(a,a')$ of $\cG_c$ is $G_c(p^{a+a'}s^{a+a'})$, so $g=a+a'$ (and $g=2(a+a')$ for the class $0$). By step~2 the entries lie in $p^{a+a'-h-nL}$. A minor of order $k$ with rows $a_1<\dots<a_k$ and columns $a'_1<\dots<a'_k$ therefore has valuation
\[
\ge\sum_i(a_i+a'_i)-k(h+nL)\ge k(k-1)-k(h+nL)=\sum_{i<k}(2i-h-nL).
\]
For (Z1) one gets in the same way $\sum_{i<k}(4i-h-n_0L)$.

\emph{5. (L3), (Z3).} If $n=1$, then $c_l(f)=2\,[(x-j_0)^{L-l}](Vf)\in\Zp$, with no change of scale. Without sites, $G_c(f)\in\Zp[X]$ for all $f\in\Zp[Y]$.

\emph{6. (L2), (Z2).} Full details are in Appendix~\ref{app:L2Z2}. Write $\PP(Wf)=Wf-R(f)$ with $R(f)=2\sum_{e\ge L}(Vf)_e(x-j_0)^{e-L}$; this series converges at $y+\tau$ since $|y-j_0|_p=p^{-1}$.
\begin{itemize}
\item The term $[\tau^h]R(f)(y+\tau)=2\sum_e\binom{e-L}{h}(y-j_0)^{e-L-h}(Vf)_e$ is integral, since $\binom{e-L}h=0$ for $e-L<h$.
\item The term $[\tau^h](Wf)(y+\tau)$ depends only on the jet of order $h$ of $f$ at $y$. The bilinear form $(P,P')\mapsto[\tau^h](W\cdot PP')(y+\tau)$ therefore has rank $\le h+1$; its entries on $\Lambda_c$ lie in $p^{a+a'-h-L}$ (in $p^{2(a+a')-h-L}$ for the class $0$).
\item For the class $0$ there is only one singular term: the site $p/2$, seen by the pole $0$, which is its own reflection.
\item Hence $\cG_c=\cA_0+\cB$ with $\cA_0$ integral and $\rank\cB\le(h+1)r$ (resp.\ $\le h+1$).
\item Expand by multilinearity in the columns, then by Laplace. A minor of order $m$ of $\cB$ vanishes if $m>(h+1)r$ and has valuation $\ge\sum_{i<m}(2i-h-L)$ otherwise (same computation as in step~4). Thus
\[
d_k\ge\min_{m\le\min(k,(h+1)r)}\sum_{i<m}(2i-h-L),
\]
and the minimum is attained at $m=\min(k,(h+1)r)$, since $(h+1)r\le 6<(h+L)/2$. For (Z2) the same argument gives $\sum_{i<\min(k,h+1)}(4i-h-L)$, since the entries lie in $p^{2(a+a')-h-L}$ and $4h-h-L<0$.\qedhere
\end{itemize}
\end{proof}

\emph{Controls.}
\begin{itemize}
\item \emph{Exact verification without specialization} (\texttt{pb\_smith\_generique.py}). For each class, the block $\cG_c$ is computed symbolically, with entries affine in $X$, in exact rationals. The properties from which the proof derives the bound are checked exactly, in Gauss valuation: for (L1) and (Z1), the valuations of the entries; for (L3) and (Z3), their integrality; for (L2) and (Z2), the properties of \S\S A.2--A.5 (identity \eqref{eq:A1}, integrality of $\Reg_c$ and $\cR_c$, number of singular pairs, valuations and rank of $\cB$). Together with Lemma~\ref{lem:A3}, this proves the bound for each instance treated. For $L=18$, $b=3,\dots,11$, and $L=16$, $b=3,\dots,13$, all odd primes $p\le 2N$ and all classes satisfying the hypothesis ($5\,377$ classes), there is no failure.
\item \emph{Upper bounds.} The same program computes the Smith exponents of the block specialized at two random points of $\mathcal O_q^{L/2}$ and at one integer point, where $\mathcal O_q$ is the unramified extension of $\Zp$ with residue field $\mathbb F_q$, $q\ge 10^5$. Every specialization bounds the generic determinantal divisors from above; when the upper and lower bounds agree for all $k$, the generic exponents are determined exactly. There is no inconsistency (upper bound below the lower bound). The generic exponents are determined exactly for $386$ of the $539$ classes (L2): all those with $r=1$, except when $p$ divides $\binom{L+1}2$ or $\binom L2$. The remaining gaps, and those of (Z2) (exactly $12$ for $L=18$, $10$ for $L=16$), are explained by Remark~\ref{rem:A8}. The lists (L1) and (Z1), which are crude bounds, are attained only for $4$ classes (Z1) out of $23$, and for no class (L1). The integer point always gave the same exponents as the points of $\mathcal O_q$.
\item \emph{Refutation test} (\texttt{pb\_arith\_lemme.py}). It uses Smith exponents at integer specializations of the $X_s$, i.e.\ upper bounds for the generic exponents: it can refute the lemma, not confirm it. $5\,314$ classes satisfying the hypothesis ($b$ up to $80$): no violation. Outside the hypothesis: $30$ violations in $30$ cases, which shows that the hypothesis is necessary.
\end{itemize}

\subsection{Prime-by-prime lower bound}
Let $\eps=1/500$ and $M\ge M_0(\eps)$, with $\eps M>2\sqrt M+1$ and $(\eps M)^2>2N$. Every prime $p\in(\eps M,2N]$ then is odd, is at least the length of every chain, and satisfies $p^2>2N$.

\begin{lemma}\label{lem:prime}
For such $p$, every minor $\Delta$ of order $K$ of $H^E$ and every integer $T$,
\begin{equation}\label{eq:51}
\vG(\Delta)\ge K\nu_p-2\sum_{i<N}\Big\lfloor\frac{2i}{p}\Big\rfloor+TK-\sum_{c=0}^{(p-1)/2}H_{e_c}(T),\qquad\nu_p=L\Big\lfloor\frac{2M}{p}\Big\rfloor.
\end{equation}
\end{lemma}

\begin{proof}
$H^E=\frac{N_b}2\Theta^tH^Y\Theta$. Column $i$ of $\Theta$ is $1/(2i)!$ times an integer vector: for $i\ge 1$ it is twice the coefficient vector of $Y\prod_{k=1}^{i-1}(Y-k^2)$, and column $0$ is $(1,0,\dots,0)$. By Cauchy--Binet, a minor of order $K$ of $H^E$ is a combination of terms $(N_b/2)^K\det\Theta[A,I]\,\det H^Y[A,B]\,\det\Theta[B,J]$, and both minors of $\Theta$ have valuation $\ge-\sum_{i<N}v_p((2i)!)$. For $p^2>2N$, $v_p((2b)!)=\lfloor 2M/p\rfloor$ and $v_p((2i)!)=\lfloor 2i/p\rfloor$. Lemmas~\ref{lem:locred}, \ref{lem:laplace} and~\ref{lem:local} conclude.
\end{proof}

\subsection{Class structure for the uniform family}
Put $u=p/M$ and $k_0=\lfloor 2/u\rfloor$. The critical set is $\cK=\{2/k:k\ge 1\}\cup\{4/(2k+1):k\ge 0\}$.

\begin{lemma}\label{lem:classes}
Assume $u\notin\cK$. Put $v_1=1-k_0u/2$ and $v_2=(k_0+1)u/2-1$. Then:
\begin{itemize}
\item $v_1,v_2\in(0,u/2)$, with $v_1+v_2=u/2$ and $v_1-v_2=2-(2k_0+1)u/2$.
\item For $c\in\{1,\dots,\frac{p-1}2\}$ and $v=c/M\notin\{v_1,v_2\}$, the chain of the class $c$ is $\{v+ku/2:k_{\min}\le k\le k_{\max}\}$ (in units of $M$), with $k_{\max}=k_0$ if $v<v_1$ and $k_0-1$ if $v>v_1$, and $k_{\min}=-k_0$ if $v<v_2$ and $-k_0-1$ if $v>v_2$. The poles are the even $k$, the sites the odd $k$, and no point is at $\pm1$.
\item This gives three regions, with $m=\min(v_1,v_2)$:
\begin{center}
\begin{tabular}{llll}
\toprule
region & length & type $(n,r)$, $k_0$ even & type $(n,r)$, $k_0$ odd\\
\midrule
$A=(0,m)$ & $m$ & $(k_0+1,k_0)$ & $(k_0,k_0+1)$\\
middle & $u/2-2m$ & \multicolumn{2}{l}{$(k_0+1,k_0+1)$ if $u<\frac4{2k_0+1}$, otherwise $(k_0,k_0)$}\\
$C=(u/2-m,u/2)$ & $m$ & $(k_0,k_0+1)$ & $(k_0+1,k_0)$\\
\bottomrule
\end{tabular}
\end{center}
\end{itemize}
\end{lemma}

\begin{proof}
$v+ku/2\le 1$ if and only if $k\le 2(1-v)/u$; this number lies in $(2/u-1,2/u)$, and its integer part is $k_0$ if and only if $v\le v_1$. Similarly $v+ku/2\ge-1$ if and only if $k\ge-2(1+v)/u$, which lies in $(-2/u-1,-2/u)$; its ceiling is $-k_0$ if and only if $v<v_2$. Finally, count the even and odd $k$ in $[-k_0,k_0]$, $[-k_0-1,k_0-1]$, $[-k_0-1,k_0]$ and $[-k_0,k_0-1]$.
\end{proof}

The condition $|c+kp/2|\le M$ is exactly $|v+ku/2|\le 1$; only the count of integers $c$ in each region is approximate. Between two consecutive points of $\cK$, the types are fixed and the lengths are affine in $u$.

\emph{Formalization} (\S\ref{ssec:lean}). Proved in Lean~4, written in integers ($u\leftrightarrow p$, $v\leftrightarrow 2c$, $v_1\leftrightarrow 2M-k_0p$, $v_2\leftrightarrow(k_0+1)p-2M$), for the numbers of poles and sites used by the formal version of Lemma~\ref{lem:local}.

\subsection{Error per prime}
\emph{Notation.} $F(u)=2\sum_{k\ge 1}(C-ku/2)_+$. For a region $R$ of type $(n,r)$, $H_R(T)=H_{e_{n,r}}(T)$, with the list of Lemma~\ref{lem:local} (empty if $n=0$). For $n\ge 2$ put $\cnt=\min\big(nL,\max(0,\lfloor\frac{T+h+nL}2\rfloor+1)\big)$; then $H=\cnt\,(T+h+nL)-\cnt\,(\cnt-1)$. Define
\[
D(T,u)=CT-\sum_R\len_R(u)\,H_R(T),\qquad\lambda_T(u)=CLk_0+D(T,u)-F(u).
\]

\begin{lemma}\label{lem:error}
For $p\in(\eps M,2N]$ with $u=p/M\notin\cK$ and $|T|\le 4$, let $B_p$ be the right-hand side of \eqref{eq:51}. Then $B_p\ge M\lambda_T(u)-\Xi$, where $\Xi$ depends only on $\eps$, $L$ and $h$.
\end{lemma}

\begin{proof}
There are four discrepancies to control.
\begin{enumerate}
\item \emph{The term $K\nu_p$.} Since $K=CM-1$, $K\nu_p=CMLk_0-Lk_0\ge CMLk_0-2L/\eps$.
\item \emph{Factorials.} $2\sum_{i<N}\lfloor 2i/p\rfloor=2\sum_{k\ge 1}(N-\lceil kp/2\rceil)_+\le M\,F(u)+2(N-CM)(2N/p+1)$.
\item \emph{The term $TK$.} $TK=CMT-T$.
\item \emph{Classes.} $\sum_cH_{e_c}(T)\le M\sum_R\len_R(u)H_R(T)+5H^*+H_0$, because an open region of length $\ell$ contains at most $\ell M+1$ values $c/M$ with $c$ an integer; at most two classes fall at $v_1$ or $v_2$; and the class $0$ contributes $H_0\le b_0(T+h+n_0L)$, with $n_0\le 2/\eps+1$. Here $H^*$ bounds $H(T)$ for all types with $n\le 2/\eps+2$ poles.
\end{enumerate}
For $u>4$, all classes are of type (L3), (Z3) or without poles: the sum over classes vanishes for $T=0$. For $u>2C$ we put $\lambda=0$; only the $N-CM$ indices $i\ge CM$ remain, at a cost $\le 2(N-CM)$.
\end{proof}

\emph{Formalization} (\S\ref{ssec:lean}). Proved in Lean~4 for every threshold $T\le 0$ (the thresholds of \S\ref{ssec:certP} are $-4$, $-2$ and $0$), under the sole hypothesis $p>\eps M$, with $\Xi=2L/\eps+4L(C+L)/\eps+3H^*$, where $H^*=\big((2\lfloor 2/\eps\rfloor+2)L+h\big)^2+(h+1)(2\lfloor 2/\eps\rfloor+2)(h+L)$. The counts there are exact: each region contributes at most $\len_R(u)M$ classes, without the ``$+1$'', and one gets $\sum_cH_{e_c}(T)\le M\sum_R\len_R(u)H_R(T)+3H^*$.

\subsection{Choice of the threshold, exact computation, prime number theorem}\label{ssec:certP}
\emph{Choice of the threshold.} We take
\begin{itemize}
\item for $L=18$: $T(u)=-4$ on $(\eps,1]$, $-2$ on $(1,8/7]$ and $0$ on $(8/7,2C]$;
\item for $L=16$: $T(u)=-4$, then $-2$ on $(1,6/5]$, then $0$.
\end{itemize}
The function $\lambda(u):=\lambda_{T(u)}(u)$ is piecewise affine with finitely many pieces, independently of $M$. The break points are the points of $\cK\cap(\eps,2C]$ and $8/7$ (for $D$), the $2/k$ (for $CLk_0$) and the $2C/k$ (for $F$). This choice maximizes $\lambda_T(u)$ at every $u$: by concavity, $D(T+1)-D(T)=C-\sum_R\len_R\,\cnt_R(T)$. This optimality is checked, but the proof does not need it: every choice of $T$ is valid.

\emph{Examples} ($L=18$; they can be checked by hand from the lists of Lemma~\ref{lem:local}).
\begin{center}
\begin{tabular}{lll}
\toprule
interval & $T$ & $D(T,u)$\\
\midrule
$(2,4]$ & $0$ & $-108+27u$\\
$(4/3,2]$ & $0$ & $-362+154u$\\
$(8/7,4/3]$ & $0$ & $-290+100u$\\
$(1,8/7]$ & $-2$ & $-282+93u$\\
$(2/3,1]$ & $-4$ & $-432+243u$\\
\bottomrule
\end{tabular}
\end{center}
For instance, on $(2,4]$ we have $k_0=0$; the middle region, of type $(1,1)$, costs $H=20+18+16=54=3L$ over a length $2-u/2$, and the other two regions cost nothing.

\emph{Exact computation} (\texttt{pb\_arith\_certif.py}; exact rationals, $3$\,s; $2\,001$ critical points, $2\,001$ pieces).
\begin{center}
\begin{tabular}{lll}
\toprule
term ($L=18$) & value & exact form\\
\midrule
$\int_\eps^{2C}CL\lfloor 2/u\rfloor\,du$ & $+2101.292558818$ & $2CL(H_{1000}-1)$\\
$\int_\eps^{2C}D(T(u),u)\,du$ & $-1218.939850838$ & $2\,001$ affine integrals\\
$-\int_\eps^{2C}F$ & $-1325.533674271$ & $-\sum_{k<9000}(2C^2/k-2C\eps+k\eps^2/2)$\\
$P_\eps=\int_\eps^{2C}\lambda$ & $-443.180966290$ & \\
$-(L+h+2)C\eps$ & $-0.396$ & $-99/250$\\
$\Pcert$ & $-443.576966290\ldots\ge-443.576966291$ & denominator of $3\,900$ digits\\
\bottomrule
\end{tabular}
\end{center}
For $L=16$: $P_\eps=-347.408527835$ and $\Pcert\ge-347.728527836$.

\emph{Independent verification} (\texttt{pb\_arith\_certif\_verif.py}), which uses neither Lemma~\ref{lem:classes} nor the closed forms. It rereads the exact table of pieces and checks that they tile $(\eps,2C]$. It recomputes $D(T,u)$ at $6\,003$ points, the cells in $v$ being found by direct search and the types by counting the chain, with the explicit lists; it also checks the optimality of $T$. Result: no discrepancy. It reintegrates $\nu$ and $F$ on their own break points and compares with the floating-point profile of an earlier program (discrepancy $\le 2\cdot 10^{-10}$). It enumerates, prime by prime, the classes of $7\,483$ primes ($M=1000$ and $3000$, $L=18$) and of $6\,733$ primes ($L=16$): no violation of $B_p\ge M\lambda-\Xi_p$, with $\Xi_p$ explicit. It evaluates the sums $M^{-1}\sum\lambda(p/M)\log p$ for $M=10^5,10^6,10^7$: $-442.51$, $-442.97$, $-443.12$, to be compared with $-443.18$.

\emph{Formalization} (\S\ref{ssec:lean}). The certificate is proved in Lean~4 for $L=18$ and $L=16$. The function $\lambda_{T(u)}$ is written there as the sum of five families of pieces given by formulas in $k$: the gain $CLk_0$; the factorials $-F$; the class bound $D(-4,u)$ on the cells $(2/(k+1),4/(2k+1)]$ and $(4/(2k+1),2/k]$ ($2\le k\le 999$), where the $H_R(-4)$ are given by the closed form $c(c+1)$, $2c=-4+h+nL$; and the four pieces of $(1,4]$ from the table above. Equality with the formal definition of $\lambda$ (that of Lemma~\ref{lem:error}) is proved at every point of $(\eps,2C]\setminus\cK$. The integral is bounded below by a sum of integer parts at scale $10^{-30}$, computed in the Lean kernel; this gives $P_\eps\ge-443.180966291$ ($L=18$) and $P_\eps\ge-347.408527836$ ($L=16$), the values above rounded down to $10^{-9}$.

\begin{lemma}[prime number theorem]\label{lem:pnt}
Let $g$ be piecewise affine on $[a,b]\subset(0,\infty)$, with finitely many pieces. Then
\[
\sum_{aM<p\le bM}g(p/M)\log p=M\int_a^bg(u)\,du+o(M).
\]
\end{lemma}

\begin{proof}
It suffices to treat $g=(\alpha+\beta u)\mathbf 1_{(a',b']}$. We have $\theta(x)=x+o(x)$ and, by partial summation, $\sum_{p\le x}p\log p=x\theta(x)-\int_2^x\theta=x^2/2+o(x^2)$. The sum is therefore $M[\alpha(b'-a')+\beta(b'^2-a'^2)/2]+o(M)$.
\end{proof}

\emph{Formalization} (\S\ref{ssec:lean}). Proved in Lean~4 for $0\le a$, from $\theta(x)\sim x$ (Mathlib, \lean{Chebyshev.\allowbreak isEquivalent\_theta\_id}). The partial summation is discrete and exact: $\sum_{p\le n}p\log p=n\theta(n)-\sum_{k<n}\theta(k)$.

\subsection{The proposition P}

\begin{proposition}[arithmetic lower bound]\label{prop:P}
Assume $\beta(4),\dots,\beta(L+2)$ rational, with common denominator $Q$. For each $M\ge 3$ let $\Delta_M$ be a minor of order $K$ of $H^E$ with $\Delta_M(\beta)\ne 0$. Then
\[
\liminf_{M\to\infty}M^{-2}\log|\Delta_M(\beta)|\ge\Pcert:=\int_\eps^{2C}\lambda(u)\,du-(L+h+2)C\eps.
\]
\end{proposition}

The proof actually bounds the content from below, without any rationality assumption:
\[
\liminf_{M\to\infty}M^{-2}\sum_p\vG(\Delta_M)\log p\ge\Pcert.
\]
Rationality is used only in Lemma~\ref{lem:product}.

\begin{proof}
Apply Lemma~\ref{lem:product} with the following choices of $B_p$.
\begin{itemize}
\item \emph{$p\le\eps M$: the crude bound} (Lemma~\ref{lem:crude}). The total cost is at most
\[
K(L+h+2)\sum_{p\le\eps M}A_p\log p\le K(L+h+2)\,\pi(\eps M)\log 2N=(L+h+2)C\eps M^2(1+o(1)).
\]
\item \emph{$p\in(\eps M,2N]$ with $p/M\notin\cK$: the right-hand side of \eqref{eq:51}}, with $T=T(p/M)$. It is $\ge M\lambda(p/M)-\Xi$ by Lemma~\ref{lem:error}.
\item \emph{The $p$ with $p/M\in\cK$: the crude bound.} $\cK\cap(\eps,2C]$ is finite and each critical value gives at most one prime. Since $A_p=1$ for $p>\sqrt{2N}$, these primes cost $O(M\log M)$ in total.
\item \emph{$p>2N$: $B_p=0$} (Lemma~\ref{lem:crude}).
\end{itemize}
By Lemma~\ref{lem:pnt},
\[
\sum_{\eps M<p\le 2N}B_p\log p\ge M^2\int_\eps^{2C}\lambda-\Xi\,\theta(2N)-O(M\log M)-o(M^2)=M^2P_\eps-o(M^2).
\]
Since $K\log Q=O(M)$, Lemma~\ref{lem:product} concludes.
\end{proof}

\emph{Formalization} (\S\ref{ssec:lean}). The assembly is proved in Lean~4. The formal statement applies to every piecewise affine function $g$ on $(\eps,2C]$ that bounds $\lambda_{T(u)}(u)$ from below for a threshold $T(u)\le 0$ (outside $\cK$): for every $\eta>0$, for all sufficiently large $M$, $M^2\big(\int_\eps^{2C}g-(L+h+2)C\eps-\eta\big)\le\log|\Delta_M(\beta)|$. The certificate of \S\ref{ssec:certP}, also proved in Lean, provides $g=\lambda$ and $\int g\ge P_\eps$ (rounded down to $10^{-9}$); hence $M^2(\Pcert-\eta)\le\log|\Delta_M(\beta)|$ for all sufficiently large $M$, for $L=18$ and $L=16$. The small primes are handled through the prime number theorem of Mathlib, $\pi(x)\sim x/\log x$, which gives the cost $(L+h+2)C\eps M^2(1+o(1))$ above. The critical primes divide $4M$ and are at most $\lfloor 4/\eps\rfloor+1$ in number. The primes in $(2CM,2N]$, at most $2L$ of them, receive the crude bound.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Take $L=16$ for the first statement and $L=18$ for the second, and assume that $\beta(4),\beta(6),\dots,\beta(L+2)$ are all rational.
\begin{enumerate}
\item \emph{A non-zero minor.} For every $M=b\ge 3$, Corollary~\ref{cor:rank} provides a non-zero minor $\Delta_M$ of order $K$ of $H^E$; it is a non-zero rational number.
\item \emph{Upper bound.} By Proposition~\ref{prop:upper} with the certificate of \S\ref{ssec:certA}, $\limsup M^{-2}\log|\Delta_M|\le\Acert$. Proposition~\ref{prop:upper} applies to every non-zero minor of order $K$ of $H^E$ (Lemma~\ref{lem:transfer}).
\item \emph{Lower bound.} By Proposition~\ref{prop:P}, $\liminf M^{-2}\log|\Delta_M|\ge\Pcert$.
\item \emph{Contradiction.} $\Pcert-\Acert\ge 9.842$ for $L=16$, and $\ge 35.154$ for $L=18$.\qed
\end{enumerate}

\begin{center}
\begin{tabular}{p{3.2cm}p{4.3cm}p{6.2cm}}
\toprule
piece & where & nature\\
\midrule
decomposition of $G_h$ & Lemma~\ref{lem:decomp} & direct computation\\
rank lemma & \S\ref{sec:rank} (Lemmas~\ref{lem:pearson}--\ref{lem:hankel}, Theorem~\ref{thm:rank}) & written proof, nothing borrowed\\
analytic upper bound & Proposition~\ref{prop:upper}, Lemma~\ref{lem:transfer}, \S\ref{ssec:certA} & written proof; certificate in ball and rational arithmetic, checked by a second program\\
arithmetic lower bound & \S\ref{sec:lower} (Lemmas~\ref{lem:product}--\ref{lem:pnt}, Proposition~\ref{prop:P}) & written proof; exact rational certificate, checked by a second program; proved in Lean~4 (\S\ref{ssec:lean}), except non-vanishing (Corollary~\ref{cor:rank})\\
prime number theorem & Lemmas~\ref{lem:crude} and~\ref{lem:pnt} & classical\\
\bottomrule
\end{tabular}
\end{center}

\section{Verification}\label{sec:verif}

\subsection{The Lean formalization}\label{ssec:lean}
The ancillary folder \texttt{lean/} contains a formalization in Lean~4 (Lean \texttt{v4.38.0-rc2}, Mathlib \texttt{v4.38.0-rc2}) of Appendix~\ref{app:L2Z2} and, beyond it, of all of \S\ref{sec:lower}: Lemmas~\ref{lem:locred}(iii), \ref{lem:laplace}, \ref{lem:local} (six cases) and~\ref{lem:prime}, i.e.\ formula \eqref{eq:51}; Lemma~\ref{lem:crude} (crude bound, for every prime); Lemmas~\ref{lem:product} (product formula), \ref{lem:classes} (class structure), \ref{lem:error} (error per prime) and~\ref{lem:pnt} (prime number theorem); the assembly of Proposition~\ref{prop:P}; and the certificate $\int\lambda$ of \S\ref{ssec:certP} for both windows. It consists of $22$ files, about $9\,000$ lines and $445$ theorems. It contains no \texttt{sorry} and no \texttt{native\_decide}; its main theorems depend only on the three standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} ($138$ checks, file \texttt{lean/VerifAxiomes\_sortie.txt}). The file \texttt{lean/README.md} gives the detailed correspondence between the Lean statements and those of this paper.

\emph{Framework.} $F$ is a field of characteristic zero with an additive valuation $v$ with values in $\Z\cup\{\infty\}$, such that $v(p)=1$ and $v(n)=0$ for every integer $n$ prime to $p$. The $X_s$ are elements of $F$ of valuation $\ge 0$. The Gauss valuation $\vG$ on $\Q(X_s)$ satisfies these hypotheses, as does that of $\Qp$; both are constructed in Lean.

\emph{Definitions.} They follow formula \eqref{eq:22}: $T_s(n)=\sum_{m<n}(-1)^m(2m+1)^{-s}$ and $\kappa_{l,j}$ as in \eqref{eq:22}; $c_{l,j}(f)=2\,(V_jf)_{L-l}$, where $V_jf$ is expanded at $j$ (Lemma~\ref{lem:A2}(i) serves as the definition of the Laurent coefficient); $G_c(P)=\sum_{j\equiv\pm c}\sum_{l=1}^Lc_{l,j}(P(x^2))\,\kappa_{l,j}$ and $\cG_c=(G_c(e_ae_{a'}))$; $G$ is the same sum over all poles $|j|\le M$, $H^Y=(G(Y^{i+j}))$ and $H_c=(G_c(Y^{i+j}))$; the basis $E$ and the matrix $H^E$ follow \S\ref{ssec:basis}, with $\Theta[k,i]=[Y^k]E_i$ and $N_b=((2M)!)^L$.

\emph{Main theorems.}
\begin{itemize}
\item \lean{lemme55\_L2\_Gc}, \lean{lemme55\_Z2\_Gc}, \lean{lemme55\_Z3\_Gc}: every minor of order $k$ of $\cG_c$ has valuation at least the sum of the first $k$ terms of the list (L2), resp.\ (Z2), resp.\ (Z3); the first also covers (L3) ($r=0$). Hypotheses: $p$ an odd prime, a single pole in the chain, and $3h+2<L$, resp.\ $3h<L$; for (Z3), $p>2M$. The cases (L1), (Z1) are also proved.
\item \lean{lemme56} (Lemma~\ref{lem:prime}): for an odd prime $p$ with $4M<p^2$ and $2N<p^2$, for $3h+2<L$ and every integer $T\le 0$, every minor $\Delta$ of order $K$ of $H^E$ satisfies \eqref{eq:51}, the $X_s$ being indeterminates. No case hypothesis is needed: the case of a class is determined by the number of poles of its chain and, for the class $0$, by the position of $p$ relative to $2M$. It relies on \lean{lemme\_local\_HY}, the corresponding bound $\vG(\Delta)\ge TK-\sum_cH_{e_c}(T)$ for $H^Y$.
\item \lean{lemme52} (Lemma~\ref{lem:crude}): for every prime $p$ and $4M\le 2N$, $\vG(F_h(E_iE_{i'}))\ge-(L+h+2)A_p$; hence \lean{lemme52\_mineur\_gauss} and \lean{lemme52\_grand}.
\item \lean{lemme51}, \lean{type\_chaine} (with \lean{type\_regionA}, \lean{type\_milieu}, \lean{type\_regionC}), \lean{lemme58}, \lean{lemme59}: Lemmas~\ref{lem:product}, \ref{lem:classes}, \ref{lem:error} and~\ref{lem:pnt}. Lemma~\ref{lem:error} is proved for the right-hand side of \eqref{eq:51} as stated in \lean{lemme56}, for $u=p/M\notin\cK$, $p>\eps M$, $K=CM-1$, $CM\le N\le CM+L$ and $T\le 0$, with $\Xi$ explicit. The theorem \lean{parametres} checks that the $N$ and $K$ of \S\ref{ssec:param} satisfy these hypotheses.
\item \lean{prop510} (Proposition~\ref{prop:P}, general form): let $x_s$ be rationals with common denominator $Q$ and, for $M$ large, $\Delta_M$ minors of order $K$ of $H^E$ that do not vanish at $x$ ($K=CM-1$, $CM\le N\le CM+L$, $C\ge 2$). Let $g$ be piecewise affine on $(\eps,2C]$ with $g(u)\le\lambda_{T(u)}(u)$ for some $T(u)\le 0$ at every $u\in(\eps,2C]\setminus\cK$. Then for every $\eta>0$ and $M$ large, $M^2\big(\int_\eps^{2C}g-(L+h+2)C\eps-\eta\big)\le\log|\Delta_M(x)|$.
\item \lean{prop510\_L18}, \lean{prop510\_L16} (Proposition~\ref{prop:P} with the certified constant): for $h=2$, $\eps=1/500$, $L=18$, $C=9$ (resp.\ $L=16$, $C=8$), $K+1=CM$ and $CM\le N\le CM+L$, under the same hypotheses, for every $\eta>0$ and $M$ large, $M^2(-443.576966291-\eta)\le\log|\Delta_M(x)|$ (resp.\ $M^2(-347.728527836-\eta)\le\log|\Delta_M(x)|$). They rest on \lean{hlam}, which proves $g=\lambda_{T(u)}$ off $\cK$ for $g$ written as five families of pieces given by formulas in $k$, and on \lean{int\_g}, which bounds $\int g$ from below; the computation itself, \lean{calcul}, is a sum of about $9\,000$ integer parts at scale $10^{-30}$ checked by the kernel (\lean{decide\ +kernel}). Negative control: for $L=18$, the kernel proves the negation of the inequality with the bound $-443.180966290$.
\end{itemize}

\emph{Beyond the paper.} The formalization also contains: the Gauss valuation on $\Q(X_s)$ (multiplicativity by the lexicographic order on monomials, extension to the fraction field); Lemma~\ref{lem:laplace} proved without the generalized Laplace expansion, which is absent from Mathlib (two applications of Cauchy--Binet reduce the bound to block-diagonal matrices, whose determinant vanishes when a class has more rows than columns, by a Frobenius--K\"onig argument, and factors by blocks otherwise); the identity $H^Y=\sum_cH_c$; the truncated Legendre formula; and the bridge between $\Q(X)$ and $\Q[X]$ (every minor of order $K$ of $H^E$ is the image of a polynomial of total degree $\le K$ whose evaluation at $\beta$ is the same minor of $H^E(\beta)$), which links Lemmas~\ref{lem:crude} and~\ref{lem:prime} to Lemma~\ref{lem:product}.

\emph{Differences with the text.} The formalization required no mathematical correction, only one precision in Lemma~\ref{lem:prime} (column $0$ of $\Theta$, now written as in Lean). It departs from the text in seven points, with no effect on the proof:
\begin{enumerate}
\item the hypothesis ``$p$ at least the length of the chain'' is replaced by $4M<p^2$, stronger but true for all the primes of Lemma~\ref{lem:prime}, since $p>\eps M>2\sqrt M+1$;
\item the lists are extended beyond their size by non-negative terms, which do not count at thresholds $T\le 0$; all the thresholds of \S\ref{ssec:certP} are of this kind, and Lemma~\ref{lem:prime} is proved for $T\le 0$ and any size $N$ with $2N<p^2$;
\item Lemma~\ref{lem:laplace} is proved by Cauchy--Binet and Frobenius--K\"onig instead of the Laplace expansion; the statement is the same;
\item for Lemma~\ref{lem:crude} the hypothesis $4M\le 2N$ is explicit, and the remark $v_2^G(\kappa_{l,j})\ge 0$ is not used;
\item Lemma~\ref{lem:classes} is written in integers; Lemma~\ref{lem:error} is proved for $T\le 0$ (the text states $|T|\le 4$) under the sole hypothesis $p>\eps M$, with exact counts; Lemma~\ref{lem:pnt} is proved for $0\le a$;
\item in Proposition~\ref{prop:P} the conclusion reads ``for every $\eta>0$, for $M$ large'', for every piecewise affine minorant of $\lambda$; small primes are handled by $\pi(x)\sim x/\log x$; critical primes are counted as divisors of $4M$; the primes in $(2CM,2N]$ receive the crude bound (instead of $\lambda=0$); the conditions on $M$ ($\eps M\ge 2$, $(\eps M)^2>4M+2N$) hold for $M$ large;
\item for the certificate, the integral (whose exact denominator has $3\,900$ digits) is not computed exactly but bounded below by integer parts at scale $10^{-30}$; the constant obtained is $P_\eps$ rounded down to $10^{-9}$, as in \S\ref{ssec:certP}.
\end{enumerate}

\emph{What is not formalized.} Lemma~\ref{lem:decomp}, i.e.\ the identity between \eqref{eq:22} and the infinite alternating sum defining $G_h$ (in Lean, $G$ is defined by \eqref{eq:22}), and the identification of $c_{l,j}$ with the partial fraction decomposition of $W(x)P(x^2)$; the non-vanishing of $\Delta_M(\beta)$, a hypothesis of the formal Proposition~\ref{prop:P}, provided by Corollary~\ref{cor:rank}; \S\ref{sec:rank} and \S\ref{sec:upper}.

\emph{Reproduction.} In a copy of \texttt{lean/} placed in a path without spaces: \texttt{lake exe cache get} (downloads about $5$\,GB of precompiled Mathlib files), \texttt{lake build}, \texttt{lake env lean VerifAxiomes.lean}. With Mathlib in cache, the build takes a few minutes, of which about one minute per certificate.

\subsection{Points deserving scrutiny}
We list the points where, in our view, an error would most likely hide.
\begin{enumerate}
\item The analytic estimates (E1)--(E4) of Proposition~\ref{prop:upper}, especially (E4) (Riemann sums with partially killed cells) and (E2) (the pole of order $L$ at distance $\frac12$ from the first site). They are written at the level ``uniform $O(\log M)$'', with brief arguments.
\item The contrast with \cite{Kr2}. For a related construction, \cite[\S7]{Kr2} considers $\beta(4..20)$ out of reach, whereas this paper reaches it with a margin of $35$ per $M^2$. The main structural difference is the cost of $p=2$: quadratic in \cite{Kr2}, $O(M\log M)$ here. One should therefore check Lemma~\ref{lem:crude} for $p=2$ (steps 2--5; it is proved in Lean, but the formal statement deserves to be compared with the text), and that the uniform family does not pay elsewhere, at odd primes, what it gains at $p=2$ (\S\S\ref{ssec:chains}--\ref{ssec:local}); \S\ref{ssec:controls} reports numerical controls on this point.
\item The twisted arithmetic (Lemmas~\ref{lem:locred} and~\ref{lem:local}): chains, sites seen by reflected poles, the rank argument of (L2), detailed in Appendix~\ref{app:L2Z2}.
\item The classification of finite solutions (Proposition~\ref{prop:finite}).
\item The certificates: proofs of the cell bounds (Lemma~\ref{lem:cells}) and handling of floating-point rounding in the analytic certificate ($\gamma_n$, margins).
\item The conventions: Lemma~\ref{lem:decomp}, normalization $w=(N_b/2)W$, basis $E_i$ (\S\ref{ssec:basis}).
\end{enumerate}
The verification programs were written by the same author as the certificate programs: they are independent in their code, not in their authorship.

\subsection{Comparison with exact determinants at finite $M$}\label{ssec:controls}
These controls are not part of the proof. They compare the bounds of the paper with the exact determinants of the same family (uniform weight, $h=2$, full determinant of order $N$). Propositions~\ref{prop:upper} and~\ref{prop:P} also hold for this determinant, with $\kappa$ more rows, at a cost $O(M\log M)$; hence $\limsup M^{-2}S\le\Acert$ and $\liminf M^{-2}\mathrm{Cn}\ge\Pcert$, where $S=\log|\det H^E(\beta)|$ is the size and $\mathrm{Cn}=\sum_p\vG(\det H^E)\log p$ the content.

\emph{(i) Size and content separately.} Data: $\log|\det|$ in ball arithmetic, and the gcd of the values at $6$ integer points, an upper bound for the content. Four fits, in $a+b/M+c\log M/M$ and $a+b/M+c/M^2$, each on two ranges of $b$, give:
\begin{center}
\begin{tabular}{lll}
\toprule
 & $L=18$ & $L=16$\\
\midrule
sizes computed ($b$) & odd, $3\le b\le 15$ ($7$ sizes) & $3\le b\le 23$ ($14$ sizes)\\
$S/M^2$ at the largest size & $-516.7$ & $-375.7$\\
$S/M^2$ extrapolated & $-481.3$ to $-485.4$ & $-358.8$ to $-362.1$\\
$\Acert$ & $-478.73$ & $-357.57$\\
$\mathrm{Cn}/M^2$ at the largest size (upper bound) & $-464.1$ & $-356.4$\\
$\mathrm{Cn}/M^2$ extrapolated & $-452.3$ to $-438.9$ & $-350.7$ to $-346.6$\\
$\Pcert$ & $-443.58$ & $-347.73$\\
\bottomrule
\end{tabular}
\end{center}
The extrapolated size stays below $\Acert$ in all four fits, by $2.5$--$6.7$ ($L=18$) and $1.2$--$4.5$ ($L=16$): the upper bound looks valid and close to optimal. The extrapolated content brackets $\Pcert$, and this test is inconclusive: at these sizes the primes $p\le 5$ or $7$ are still outside the local regime, and the region $u<2/M$, which contributes about $-10$ to $P_\eps$, contains no prime.

\emph{(ii) End-to-end test of the arithmetic chain.} At finite $M$, Lemmas~\ref{lem:crude}--\ref{lem:local} give for each prime an exact bound $\beta_p\le\vG(\det H^Y)$, with no limit. We compare $\beta_p$ with $m_p=\min_xv_p(\det H^Y(x))$ over $8$ random integer points, an upper bound for $\vG$; the chains and lists of Lemma~\ref{lem:local} are recoded from the text. For $L=18$, $b=3,\dots,11$, and $L=16$, $b=3,\dots,13$: $656$ prime-by-prime tests, no violation. In the local regime ($603$ tests), $\beta_p=m_p$ in $586$ cases, the maximal gap being $5$ units ($p=13$). The whole gap between the total bound and the content comes from the primes $p\le 7$, which receive the crude bound. This test can only refute; Lemma~\ref{lem:local} is controlled otherwise, without specialization, by Appendix~\ref{app:L2Z2} and the exact verification of \S\ref{ssec:local}.

\emph{(iii) Content criterion.} The quantity $E_N=(S-\mathrm{Cn})/N^2$ satisfies, by the theorem, $\limsup E_N\le(\Acert-\Pcert)/C^2$, i.e.\ $-0.434$ ($L=18$) and $-0.154$ ($L=16$). At the largest sizes, $E_{140}\approx-0.60$ ($L=18$) and $E_{188}\approx-0.28$ ($L=16$). Assuming that the content tends to $\int\lambda\approx P_\eps$, as (ii) suggests, and the size to the extrapolated values of (i), $E_\infty\approx-0.47$ to $-0.52$ ($L=18$) and $-0.18$ to $-0.23$ ($L=16$). These values are compatible with the theorem and indicate that both bounds are nearly optimal; an error making $\Acert$ too optimistic by more than a few units per $M^2$ would likely be visible in (i).

\subsection{Code and data}\label{ssec:code}
Environment: Python 3.10 with mpmath 1.3, numpy 2.2, python-flint 0.9 (arb) and scipy 1.15 (HiGHS); Lean \texttt{v4.38.0-rc2} with Mathlib \texttt{v4.38.0-rc2}. The ancillary files (folder \texttt{anc/} of the arXiv submission) contain the Lean project (\texttt{lean/}) and the certificate programs with their outputs (\texttt{certificates/}); all commands are run inside \texttt{certificates/}:
\begin{center}
\begin{tabular}{p{4.0cm}p{9.6cm}}
\toprule
role & command (output)\\
\midrule
analytic certificate, $L=18$ & \texttt{python pb\_certif\_rigoureux.py 320 2 1500 120 1/10 pb\_certif\_L18\_C9.json} ($\approx 5$ min)\\
same, $L=16$ & add \texttt{16 8 1023/500 89/125} ($\approx 5$ min)\\
independent verification & \texttt{python pb\_certif\_verif.py pb\_certif\_L18\_C9.json} ($\approx 2$ min)\\
arithmetic certificate & \texttt{python pb\_arith\_certif.py 18 500} (or \texttt{16 500}) ($3$ s)\\
independent verification & \texttt{python pb\_arith\_certif\_verif.py 18 1000,3000} ($\approx 40$ s)\\
Lean & \texttt{lake exe cache get; lake build; lake env lean VerifAxiomes.lean}\\
\bottomrule
\end{tabular}
\end{center}
The ancillary folder \texttt{certificates/} also contains the programs for the numerical control of the rank lemma (\texttt{pb\_rang\_general.py}), the exact verification of the local lemma (\texttt{pb\_smith\_generique.py}), its refutation test (\texttt{pb\_arith\_lemme.py}) and the end-to-end test of \S\ref{ssec:controls}(ii) (\texttt{pb\_bout\_en\_bout.py}), with their outputs; the file \texttt{README.md} of the ancillary files lists all commands. The size/content comparison of \S\ref{ssec:controls}(i) reads data from an earlier, separate computation and is not included. The code in the ancillary files (Lean and Python) is released under the Apache License, Version~2.0 (file \texttt{anc/LICENSE}).

\appendix
\section{Detailed proof of the cases (L2) and (Z2) of Lemma~\ref{lem:local}}\label{app:L2Z2}

This appendix gives step~6 of the proof of Lemma~\ref{lem:local} in detail. It uses only formula \eqref{eq:22}, the rewriting of the sums $T_s$ in \S\ref{ssec:chains} and the definition of the lattice $\Lambda_c$ (Lemma~\ref{lem:locred}(ii)). The computations hold for arbitrary $h$; the condition $3h+2<L$, true here ($h=2$, $L\ge 16$), is used only in \S\ref{ssec:A7}.

\emph{Framework.} $p$ is an odd prime, and we are in one of two cases.
\begin{itemize}
\item Case (L2): $c\in\{1,\dots,\frac{p-1}2\}$; the chain of $c$ has a single pole $j_0$ ($n=1$) and $r\in\{1,2\}$ sites.
\item Case (Z2): $c=0$, $n_0=1$, and the sites $\pm\frac p2$ lie in $[-M,M]$.
\end{itemize}

\emph{Notation.} The poles of $W=2/D_b^L$ are the integers of $[-M,M]$, all of order $L$. For a rational function $g$ regular at $y$, write $g^y_\alpha=[\tau^\alpha]\,g(y+\tau)$. For every polynomial $f$, $c_{l,j}(f)$ is the coefficient of $(x-j)^{-l}$ in the Laurent expansion of $Wf$ at $j$, and $\PP_j(Wf)=\sum_{l=1}^Lc_{l,j}(f)(x-j)^{-l}$ is the principal part of $Wf$ at $j$. When $\deg_x(Wf)\le-1$ this is the definition of \S\ref{sec:functional}; for other $f$, this formula defines $G_c$ on jets (Lemma~\ref{lem:locred}(i)). A \emph{singular pair} is a pair $(j,y)$ made of a pole $j$ of the class and a half-integer $y\in(j,M)$ with $p\mid 2(y-j)$; we write $\cP_c$ for their set.

\subsection{Geometry of the class}

\begin{lemma}\label{lem:A1}
\begin{enumerate}[label=(\alph*)]
\item Case (L2). The integers $j_0\pm p$ lie outside $[-M,M]$, and the chain is contained in $\{j_0-\frac p2,\ j_0,\ j_0+\frac p2\}$. Its length $1+r$ is therefore $\le 3\le p$: the hypothesis ``$p\ge$ length'' is automatic. The poles of the class are $j_0$ and $-j_0$, and $2j_0$ is a unit of $\Zp$.
\item Case (L2). For $j\in\{j_0,-j_0\}$, $j$ is the only pole congruent to $j$ modulo $p$.
\item Case (L2). $\cP_c$ contains $(j_0,j_0+\frac p2)$ if $j_0+\frac p2$ is a site of the chain, $(-j_0,-j_0+\frac p2)$ if $j_0-\frac p2$ is a site of the chain, and nothing else. Hence $\#\cP_c=r$.
\item Case (Z2). The only pole congruent to $0$ is $0$. We have $M<p<2M$ and $\cP_0=\{(0,\frac p2)\}$.
\item Let $j$ be a pole of the class. For every pole $j'\ne j$, $j-j'$ is a unit. If $(j,y)\in\cP_c$, then $y-j=\frac p2$, so $v_p(y-j)=1$, and $y-j'$ is a unit for every pole $j'\ne j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The integer $j_0+p$ is congruent to $c$ and $>j_0\ge-M$; if it were $\le M$ it would be a second pole of the chain. Likewise for $j_0-p$. A point $j_0+k\frac p2$ of the chain with $|k|\ge 2$ would place $j_0+p$ or $j_0-p$ between $j_0$ and itself, hence in $[-M,M]$. The poles congruent to $-c$ are the opposites of those of the chain, whence the poles $\pm j_0$. Finally $j_0\equiv c\not\equiv 0\pmod p$, and $p$ is odd.

(b) The poles congruent to $j_0$ are those of the chain. By reflection, $-j_0$ is the only pole congruent to $-j_0$.

(c) Let $(j,y)\in\cP_c$. The integer $2(y-j)$ is odd and positive, so $2(y-j)=(2m+1)p$ with $m\ge 0$. If $m\ge 1$, then $-M\le j<j+p<y<M$, and $j+p$ would be a second pole congruent to $j$, contradicting (b). So $y=j+\frac p2$. For $j=j_0$, the condition $y<M$ says that the half-integer $j_0+\frac p2$, which is $>-M$, lies in $[-M,M]$: it is a site of the chain. For $j=-j_0$, it reads $j_0-\frac p2>-M$, which is the condition for $j_0-\frac p2$ to be a site. By (a) there is no other site.

(d) If $p\le M$, $p$ would be a second pole congruent to $0$. The sites $\pm\frac p2$ lie in $[-M,M]$, so $p<2M$. For $y=(2m+1)\frac p2<M$ we have $m=0$, since $\frac{3p}2>M$.

(e) $2(y-j')=p+2(j-j')$. This integer is divisible by $p$ if and only if $j'\equiv j\pmod p$, which (b) and (d) exclude for $j'\ne j$. The same argument applies to $j-j'$.
\end{proof}

\subsection{Regular and singular parts}
By \eqref{eq:22}, for every polynomial $f$, $G_c(f)=\sum_j\sum_{l=1}^Lc_{l,j}(f)\,\kappa_{l,j}$, where $j$ runs over the poles of the class. The formula of \S\ref{ssec:chains}, $(-1)^j2^sT_s(M-j)=\sum_{y\in(j,M)}(-1)^{y-\frac12}(y-j)^{-s}$, gives
\[
\kappa_{l,j}=(-1)^h\binom{l+h-1}{h}\Big[(-1)^j\,2^{l+h}X_{l+h}-\sum_{y\in(j,M)}(-1)^{y-\frac12}\,(y-j)^{-l-h}\Big],
\]
the sum running over half-integers. Isolating the $y$ with $(j,y)\in\cP_c$, we write $\kappa_{l,j}=\kappa^{\mathrm{reg}}_{l,j}+\kappa^{\mathrm{sing}}_{l,j}$ with
\[
\kappa^{\mathrm{sing}}_{l,j}=\sum_{y:(j,y)\in\cP_c}\eps_y\,(-1)^h\binom{l+h-1}{h}(y-j)^{-l-h},\qquad\eps_y=-(-1)^{y-\frac12}.
\]
Here $\kappa^{\mathrm{reg}}_{l,j}\in\Zp[X]$: the coefficient of $X_{l+h}$ is an integer, and for the other $y$, $y-j=\frac{2m+1}2$ with $p\nmid 2m+1$ is a unit, since $p$ is odd. For $z\ne 0$, $(-1)^h\binom{l+h-1}{h}z^{-l-h}=[\tau^h](z+\tau)^{-l}$. We obtain
\begin{equation}\label{eq:A1}
G_c=\Reg_c+\Sing_c,\qquad\Reg_c(f)=\sum_{j,l}c_{l,j}(f)\,\kappa^{\mathrm{reg}}_{l,j},\qquad\Sing_c(f)=\sum_{(j,y)\in\cP_c}\eps_y\,\big(\PP_j(Wf)\big)^y_h.
\end{equation}
All the dependence on $X$ is in $\Reg_c$.

\subsection{Local expansions}
Let $j$ be a pole of the class and $u=x-j$. Write $W=2u^{-L}V_j$ with $V_j=\prod_{j'\ne j}(x-j')^{-L}$, the product over the other poles. Let $S_j=\Zp[x]\big[(x-j')^{-1}:j'\ne j\big]\subset\Qp(x)$. Since the $j-j'$ are units (Lemma~\ref{lem:A1}(e)), Taylor expansion at $j$ is a ring homomorphism $\iota_j:S_j\to\Zp[[u]]$.

If $(j,y)\in\cP_c$, the $y-j'$ ($j'\ne j$) are also units, and Taylor expansion at $y$ is a homomorphism $\iota_y:S_j\to\Zp[[\tau]]$. Let $\sigma:\Zp[[u]]\to\Zp[[\tau]]$ be the substitution $u\mapsto(y-j)+\tau$: the coefficient of $\tau^\alpha$ in $\sigma\big(\sum_ea_eu^e\big)$ is $\sum_ea_e\binom e\alpha(y-j)^{e-\alpha}$, a convergent series since $v_p(y-j)=1$. It is a ring homomorphism, and $\sigma\circ\iota_j=\iota_y$ on $S_j$: both agree on $\Zp$ and on $x$ (sent to $y+\tau$), hence on the inverses of the $x-j'$.

\begin{lemma}\label{lem:A2}
Let $f\in\Zp[Y]$ and let $(V_jf)_e\in\Zp$ be the coefficients of $\iota_j\big(V_j(x)f(x^2)\big)$.
\begin{enumerate}[label=(\roman*)]
\item $c_{l,j}(f)=2\,(V_jf)_{L-l}\in\Zp$ for $1\le l\le L$.
\item If $(j,y)\in\cP_c$, the rational function $R_j(f)=Wf-\PP_j(Wf)$ is regular at $y$, and
\[
\big(R_j(f)\big)^y_h=2\sum_{e\ge L+h}\binom{e-L}{h}(y-j)^{e-L-h}\,(V_jf)_e\in\Zp.
\]
\item If $(j,y)\in\cP_c$, then $v_p(W^y_\gamma)\ge-L-\gamma$ for all $\gamma\ge 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $f(x^2)\in\Zp[u]$, so $V_jf\in S_j$. Since $Wf=2u^{-L}V_jf$, the coefficient of $u^{-l}$ is $2(V_jf)_{L-l}$.

(ii) By (i), $\PP_j(Wf)=2\sum_{e<L}(V_jf)_eu^{e-L}$. Let $g=V_jf-\sum_{e<L}(V_jf)_eu^e\in S_j$. Then $R_j(f)=2u^{-L}g$ and $\iota_j(g)=u^LF$ with $F=\sum_{e\ge L}(V_jf)_eu^{e-L}\in\Zp[[u]]$. Taylor expansion at $y$ is multiplicative on rational functions regular at $y$; it gives, in $\Qp[[\tau]]$,
\[
(y-j+\tau)^L\,\iota_y\big(R_j(f)\big)=2\,\iota_y(g)=2\,\sigma\big(\iota_j(g)\big)=2\,(y-j+\tau)^L\,\sigma(F).
\]
Since $y\ne j$, $(y-j+\tau)^L$ is invertible in $\Qp[[\tau]]$. Hence $\iota_y(R_j(f))=2\sigma(F)$, whose coefficient of $\tau^h$ is the stated sum. The terms with $e-L<h$ vanish (binomial coefficient), and the others lie in $\Zp$.

(iii) $W(y+\tau)=2(y-j+\tau)^{-L}\prod_{j'\ne j}(y-j'+\tau)^{-L}$. The product lies in $\Zp[[\tau]]$, and $(y-j+\tau)^{-L}=\sum_\gamma\binom{-L}{\gamma}(y-j)^{-L-\gamma}\tau^\gamma$ has coefficients of valuation $\ge-L-\gamma$.
\end{proof}

\subsection{Integrality}
For $c\ne 0$, $e_k=\big(\frac{Y-j_0^2}{2j_0}\big)^k$ lies in $\Zp[Y]$, since $2j_0$ is a unit; for $c=0$, $e_k=Y^k$. Let $f=e_k$. Then $\Reg_c(f)\in\Zp[X]$, by Lemma~\ref{lem:A2}(i) and because the $\kappa^{\mathrm{reg}}_{l,j}$ lie in $\Zp[X]$. For $(j,y)\in\cP_c$, $\big(\PP_j(Wf)\big)^y_h=(Wf)^y_h-\big(R_j(f)\big)^y_h$, the three functions being regular at $y$. Hence $\Sing_c=\cB_c-\cR_c$ with
\[
\cB_c(f)=\sum_{(j,y)\in\cP_c}\eps_y\,(Wf)^y_h,\qquad\cR_c(f)=\sum_{(j,y)\in\cP_c}\eps_y\,\big(R_j(f)\big)^y_h\in\Zp\quad\text{(Lemma~\ref{lem:A2}(ii))}.
\]
Since $e_ae_{a'}=e_{a+a'}$,
\[
\cG_c=\cA_0+\cB,\qquad\cA_0=\big(\Reg_c(e_{a+a'})-\cR_c(e_{a+a'})\big)_{a,a'<b_c},\qquad\cB=\big(\cB_c(e_ae_{a'})\big)_{a,a'<b_c}.
\]
The entries of $\cA_0$ lie in $\Zp[X]\subset R_p$; those of $\cB$ are rationals, free of $X$.

\subsection{Rank and valuations of $\cB$}
For polynomials $P,P'$ and $(j,y)\in\cP_c$,
\[
(WPP')^y_h=\sum_{\alpha+\beta+\gamma=h}P^y_\alpha\,P'^y_\beta\,W^y_\gamma.
\]
Hence
\[
\cB=\sum_{(j,y)\in\cP_c}\eps_y\,J_y^t\,\cW_y\,J_y,\qquad J_y=\big((e_a)^y_\alpha\big)_{\alpha\le h,\ a<b_c},\qquad\cW_y=\big(W^y_{h-\alpha-\beta}\big)_{\alpha,\beta\le h},
\]
with $W^y_\gamma=0$ for $\gamma<0$. The matrix $J_y$ has $h+1$ rows, so $\rank\cB\le(h+1)\#\cP_c$: at most $(h+1)r$ in case (L2), and $h+1$ in case (Z2).

\emph{Valuations.} Case (L2): for $j\in\{j_0,-j_0\}$, $(x-j_0)(x+j_0)=(x-j)(x+j)$, so
\[
e_a(y+\tau)=(2j_0)^{-a}(y-j+\tau)^a(y+j+\tau)^a,\qquad(y-j+\tau)^a=\sum_{\alpha'}\binom a{\alpha'}\Big(\frac p2\Big)^{a-\alpha'}\tau^{\alpha'}.
\]
Here $y+j=2j+\frac p2$ is a unit, so $v_p\big((e_a)^y_\alpha\big)\ge a-\alpha$. Case (Z2): $(Y^a)^y_\alpha=\binom{2a}{\alpha}(\frac p2)^{2a-\alpha}$, zero if $\alpha>2a$, has valuation $\ge 2a-\alpha$. With Lemma~\ref{lem:A2}(iii), each term $(e_a)^y_\alpha(e_{a'})^y_\beta W^y_\gamma$ with $\alpha+\beta+\gamma=h$ has valuation $\ge(a-\alpha)+(a'-\beta)-L-\gamma=a+a'-h-L$. Hence $v_p(\cB[a,a'])\ge a+a'-h-L$ in case (L2), and $\ge 2(a+a')-h-L$ in case (Z2).

\subsection{A determinantal lemma}

\begin{lemma}\label{lem:A3}
Let $R$ be a discrete valuation ring with valuation $v$ and fraction field $F$. Let $A_0\in M_n(R)$ and $\cB\in M_n(F)$ of rank $\le\rho$, with $v(\cB[a,a'])\ge s(a+a')-\mu$ for all $0\le a,a'<n$, where $s>0$. Then, for $1\le k\le n$,
\[
d_k(A_0+\cB)\ge\min_{0\le m\le\min(k,\rho)}\ \sum_{i<m}(2si-\mu).
\]
\end{lemma}

\begin{proof}
Let $I,J$ be subsets with $k$ elements. By multilinearity in the columns, then Laplace expansion by blocks of columns,
\[
\det(A_0+\cB)[I,J]=\sum_{S\subset I,\ T\subset J,\ |S|=|T|}\pm\det\cB[S,T]\,\det A_0[I\setminus S,J\setminus T].
\]
If $|S|>\rho$, $\det\cB[S,T]=0$; the second factor always lies in $R$. If $|S|=|T|=m$, each term of the expansion of $\det\cB[S,T]$ is a product of $m$ entries $\cB[a_i,a'_i]$, where the $a_i$ run over $S$ and the $a'_i$ over $T$. Since $m$ distinct non-negative integers have sum $\ge m(m-1)/2$, its valuation is
\[
\ge s\Big(\sum_{a\in S}a+\sum_{a'\in T}a'\Big)-m\mu\ge s\,m(m-1)-m\mu=\sum_{i<m}(2si-\mu).\qedhere
\]
\end{proof}

\subsection{Conclusion}\label{ssec:A7}
Apply Lemma~\ref{lem:A3} with $R=R_p$, $A_0=\cA_0$ and $\mu=h+L$.
\begin{itemize}
\item Case (L2): $s=1$ and $\rho=(h+1)r\le 2h+2$. For $i<\rho$, $2i-h-L\le 3h+2-L<0$, so $\sum_{i<m}(2i-h-L)$ decreases for $0\le m\le\rho$, and the minimum in Lemma~\ref{lem:A3} is attained at $m=\min(k,\rho)$:
\[
d_k(\cG_c)\ge\sum_{i<\min(k,(h+1)r)}(2i-h-L),
\]
the sum of the first $k$ terms of the list (L2).
\item Case (Z2): $s=2$ and $\rho=h+1$. For $i\le h$, $4i-h-L\le 3h-L<0$. Hence $d_k(\cG_0)\ge\sum_{i<\min(k,h+1)}(4i-h-L)$, the sum of the first $k$ terms of the list (Z2).
\end{itemize}
\emph{Hypotheses used.} $p$ odd, so that $2$ and $2j_0$ are units and $v_p(\frac p2)=1$; $n=1$, resp.\ $n_0=1$, through Lemma~\ref{lem:A1}; and $3h+2<L$. Nothing else on $p$, $b$ or $N$.

\subsection{Remark: sharpness of the lists (L2) and (Z2)}
\begin{remark}\label{rem:A8}
This remark is not used in the proof. It gives the exact value of $d_{b_c}(\cG_c)$, which independently controls the bookkeeping of singular terms.
\begin{itemize}
\item \emph{Structure.} $e_k$ vanishes to order $k$ at $\pm j_0$, and $Y^k$ to order $2k$ at $0$. Hence $G_c(e_k)=0$ for $k\ge b_c$: the entries of $\cG_c$ with $a+a'\ge b_c$ vanish, and $\det\cG_c=\pm\,G_c(e_{b_c-1})^{b_c}$.
\item \emph{(L2), full rank.} In $G_c(e_{L-1})$ only $l=1$ occurs: $c_{1,j_0}=2V_{j_0}(j_0)$ is a unit, and $c_{1,-j_0}=-c_{1,j_0}$ by parity. The terms in $X_{h+1}$ cancel. If $r=1$, a single singular term remains, of valuation $-(h+1)$; hence $d_L(\cG_c)=-(h+1)L$, exactly the sum of the list (L2). If $r=2$, the two singular terms equal $\eps_y(-1)^hc_{1,\pm j_0}(\frac p2)^{-h-1}$ with $y=\pm j_0+\frac p2$; they cancel, since $\eps_{j_0+p/2}=\eps_{-j_0+p/2}$ (the exponents differ by $2j_0$). Then $\det\cG_c\in\Zp$, whereas the list gives $-2(h+1)(L-h-1)$ at full rank, i.e.\ $-90$ for $L=18$ and $-78$ for $L=16$.
\item \emph{(L2), ranks $1$ and $2$.} For $h=2$, the leading term of $\cB[0,0]$ is proportional to $\binom{L+1}2$, and that of the minor $\cB[\{0,1\},\{0,1\}]$ to $\binom L2$. If $p$ divides one of them, $d_1$ or $d_2$ exceeds the list by at least $1$.
\item \emph{(Z2).} In $G_0(Y^{L/2-1})$ only $l=2$ occurs: $WY^{L/2-1}=2x^{-2}V_0$, with $V_0(0)$ a unit and $V_0'(0)=0$. Hence $G_0(Y^{L/2-1})=2V_0(0)\,\kappa_{2,0}$, of Gauss valuation $-(h+2)$: the coefficient of $X_{h+2}$ is a unit since $p>M\ge 3$, and the constant contains a single singular term, $(\frac p2)^{-h-2}$. Hence $d_{L/2}(\cG_0)=-(h+2)\frac L2$, which is $h(\frac L2-h-1)$ more than the sum $(h+1)(h-L)$ of the list (Z2), i.e.\ $12$ for $L=18$ and $10$ for $L=16$.
\end{itemize}
\end{remark}

\emph{Controls} (\texttt{pb\_smith\_generique.py}). For $L=18$, $b=3,\dots,11$, and $L=16$, $b=3,\dots,13$, and for all odd primes $p\le 2N$, the properties of \S\S A.2--A.5 were checked exactly, symbolically in $X$: $539$ classes (L2) and $47$ classes (Z2), all satisfying the hypothesis; no failure. The facts ``Structure'' and ``full rank'' of Remark~\ref{rem:A8} were checked exactly for $L\in\{16,18\}$ and $b=3,\dots,13$: $600$ classes (L2) with $r=1$, $54$ with $r=2$ and $54$ classes (Z2); no exception.

\medskip
\noindent\emph{Note.} The works \cite{Kr1}, \cite{Kr2}, \cite{Tw1}, \cite{Tw2} and \cite{Tw3} are deposited on the Hexagon server (hexagonmath.org); they are not refereed, and their authors state that they were produced mainly by an AI system. The works \cite{Go1} and \cite{Go2} are also deposited on Hexagon and are not refereed.

\end{document}